\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{upquote,needspace}
\usepackage[textwidth=160mm,textheight=242mm,headheight=14pt,headsep=6mm,footskip=11mm]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools}
\usepackage{microtype,booktabs,fancyhdr,tikz,xurl}
\usetikzlibrary{arrows.meta,calc,patterns}
\definecolor{ink}{HTML}{193849}
\definecolor{sea}{HTML}{006C71}
\definecolor{rust}{HTML}{AD431C}
\definecolor{ghost}{HTML}{77919C}
\usepackage[colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea]{hyperref}
\hypersetup{pdftitle={When Belief Propagation Converges to the Wrong Decision},
 pdfauthor={Yusuke Watanabe},
 pdfsubject={Face closure and marginal probabilities in Ising graph covers},
 pdfkeywords={belief propagation, graph covers, frustrated Ising models, Bethe free energy, marginal decisions}}
\newtheorem{mainthm}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\newtheorem{theorem}[lemma]{Theorem}
\theoremstyle{definition}
\newtheorem{conjecture}[lemma]{Conjecture}

\numberwithin{equation}{section}
\DeclareMathOperator{\atanh}{atanh}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\Var}{Var}

\DeclareMathOperator{\sech}{sech}
\DeclareMathOperator{\Fix}{Fix}
\DeclareMathOperator*{\argmin}{arg\,min}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\PP}{\mathbb P}
\newcommand{\eps}{\varepsilon}
\newcommand{\qb}{q_{\rm f}}
\newcommand{\qd}{q_{\rm d}}
\newcommand{\bp}{{\rm BP}}
\newcommand{\cA}{\mathcal A}
\newcommand{\cZ}{\mathcal Z}
\newcommand{\cR}{\mathcal R}
\newcommand{\pf}{P_{\rm flat}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\tikzset{edge/.style={draw=ink,line width=.9pt,line cap=round},
 nodept/.style={circle,draw=ink,fill=white,inner sep=0pt,minimum size=5pt,line width=.9pt},
 accent/.style={draw=sea,line width=1.55pt,line cap=round},
 neg/.style={draw=rust,line width=1.3pt,dashed},
 dir/.style={-{Stealth[length=4pt]},line width=.85pt,draw=ink}}
\title{\bfseries\color{ink}When Belief Propagation Converges\\to the Wrong Decision\\[5pt]
\large\normalfont\color{sea}Face closure and marginal probabilities in Ising graph covers}
\author{Yusuke Watanabe}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We exhibit a fully frustrated Ising model on the square torus for
which four synchronous updates of belief propagation (BP) give the
Bayes decision at every site.
Continuing the same iteration to its unique fixed point makes the
decision wrong at exactly half the sites. We prove this for explicit
fields and couplings on every even torus of side at least eight.
The excess expected Hamming loss exceeds \(0.00821\) per site.

How many elementary squares must close to change the decision?
We weight each labelled \(M\)-sheeted cover \(H\) by
\(Z_H e^{qB_H}\), where \(Z_H\) is its Ising partition function
and \(B_H\) counts closed lifts of elementary squares. All covers
give the same BP iterates from uniform messages, yet the exact
even-column marginal averaged over covers crosses one half at \(q=\log M+O(1)\).
For a fixed torus we derive a variational formula for the pressure.
The reward at which half the squares close in expectation has a
limiting offset from \(\log M\). So does the first decision tie
for all but at most countably many nearby fields.

The decision can change before or after half closure. With the
even-column field a fraction
\(\alpha\in(0,1)\) of the way from the BP tie to the one-sheet
tie, the decision threshold minus the half-closure threshold tends
to \(\log(2\alpha)\) as the coupling vanishes and \(M\) grows.
\end{abstract}


\section{Introduction}

Suppose a binary marginal is just above one half. An iterative
algorithm reaches the correct side, crosses the decision boundary,
and converges on the other side. One might look for a competing
fixed point, a poor initialization, or an instability of the
iteration. We give a lattice example in which there is only one
positive normalized fixed point, uniform messages converge to it,
and the Bethe variational problem has a unique optimum. The same
calculation makes the wrong decision at a positive fraction of
the sites, however large the lattice becomes.

The example suggests an experiment with the graph. Keep every
local update of belief propagation (BP) unchanged and vary how
often a walk around an elementary square returns to its starting
point. Does the exact marginal change sides? How many squares
have to close before it does?

\subsection{One lattice, two decisions}

Let \(G_n=(\Z/n\Z)^2\) have nearest-neighbour edges, with \(n\ge8\)
even. The first coordinate is the column. On any finite graph used
below the spin law is
\begin{equation}\label{eq:ising}
 \PP_H(\sigma)=Z_H^{-1}\exp E_H(\sigma),\qquad
 E_H(\sigma)=\sum_{ij\in E(H)}J_{ij}\sigma_i\sigma_j+
              \sum_{i\in V(H)}h_i\sigma_i,\qquad \sigma_i\in\{-1,1\}.
\end{equation}
The marginal decision for Hamming loss selects the more probable
spin. By a wrong decision we mean disagreement with this Bayes
decision at a site with a strict majority.

Our running example has positive horizontal couplings and
negative vertical couplings precisely in odd columns. Put
\begin{equation}\label{eq:parameters}
 |\tanh J_e|=\tfrac12,\qquad
 \tanh h_{\rm even}=-\tfrac25,\qquad
 \tanh h_{\rm odd}=\tfrac45 .
\end{equation}
Every elementary square has negative sign product.
Throughout, one iteration updates all directed messages in parallel
and then reads the beliefs.

\begin{figure}[tb]
\centering
\begin{minipage}[c]{.327\linewidth}
\centering
\begin{tikzpicture}[x=.79cm,y=.75cm]
\foreach \i in {0,...,4}{
 \ifodd\i\relax \draw[neg] (\i,0)--(\i,3);
 \else \draw[edge] (\i,0)--(\i,3);\fi}
\foreach \j in {0,...,3}{\draw[edge] (0,\j)--(4,\j);}
\foreach \i in {0,...,4}{
 \foreach \j in {0,...,3}{
  \ifodd\i\relax \node[nodept,fill=ink] at (\i,\j) {};
  \else \node[nodept] at (\i,\j) {};\fi}
 \ifodd\i\relax \node[font=\footnotesize,ink] at (\i,-.44) {\(+\)};
 \else \node[font=\footnotesize,ink] at (\i,-.44) {\(-\)};\fi}
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}[c]{.66\linewidth}
\centering\small\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}lcc@{}}
\toprule
Positive probability & Even columns & Odd columns\\
\midrule
Exact & \(>0.50821\) & \(>0.50656\)\\
Four updates & \((0.52636,0.52638)\) & \((0.56387,0.56390)\)\\
BP limit & \(\mathbf{(0.48959,0.48960)}\) & \(>0.655\)\\
\bottomrule
\end{tabular}
\end{minipage}
\caption{A patch of the periodic lattice. Dashed bonds have negative
coupling. Signs below the columns indicate the applied fields. All
entries in the table are bounds valid for every even side \(n\ge8\).
The open circles mark the even columns, where the decision changes.}
\label{fig:lattice}
\end{figure}

\begin{mainthm}[Convergence and decisions]\label{thm:decision}
On every \(G_n\) with \eqref{eq:parameters}, the exact majority is
positive at every site. BP from uniform messages gives the correct
decision everywhere after four iterations. It converges to the
unique positive normalized fixed point, which selects the negative
spin in every even column. There the absolute probability error
also increases from the fourth update to the limit.
The mean excess expected Hamming loss
at the limit exceeds \(0.00821\) per site. These conclusions hold
on every finite cover in which all elementary squares close.
\end{mainthm}

The table in Figure~\ref{fig:lattice} illustrates the size of the
effect. The fraction of sites at which the decisions differ is
\(1/2\). The increase in error probability is much smaller because
many of these decisions are close. For uniqueness we prove a
strong convexity criterion based on a fractional decomposition
of the edge set into frustrated squares. Convergence from uniform
messages and the signs of the true marginals each need a separate
argument.

\subsection{From one sheet to a law on covers}

Replace each vertex by \(M\) copies. Each edge becomes a perfect
matching of the two fibres. Choose these matchings independently
and uniformly under \(\PP_{\rm u}\), with expectation \(\E_{\rm u}\).
Each copy inherits its base parameters. We allow disconnected
covers and keep the sheet labels.

Let \(U\) and \(Q\) send each lifted vertex to its eastern and
northern neighbour, respectively. Starting at a lifted southwest
corner \(i\), the two paths around a square reach \(QUi\) and
\(UQi\). These vertices project to the same northeast corner
but may lie on different sheets. The square \emph{closes} at
\(i\) if the two paths meet. Write
\[
 T=n^2,\qquad S=TM,\qquad B_H=\#\{i:UQi=QUi\}.
\]
The \(T\) base faces give \(S\) possible starting corners.
A cover is \emph{flat} if \(B_H=S\).

Each lifted vertex receives one message along each incident base
edge. Starting from uniform messages, induction on the updates
therefore gives the base BP iteration on every sheet. This
argument does not require every BP fixed point on the cover to
descend to the base.

We vary the sampling law of the cover while keeping the BP
iteration fixed. The joint law of the cover and spins is
\begin{equation}\label{eq:joint}
 \PP_q(H,\sigma)=
 \frac{\PP_{\rm u}(H)\exp(E_H(\sigma)+q B_H)}
      {\E_{\rm u}[Z_H e^{q B_H}]} .
\end{equation}
Equivalently, sample \(H\) with weight \(Z_H e^{qB_H}\) relative
to \(\PP_{\rm u}\), then sample its spins by \eqref{eq:ising}.
Even at \(q=0\) the cover weight includes \(Z_H\). Increasing
\(q\) rewards each additional closed square and leaves the
conditional spin law on a given cover unchanged.

Write \(\rho_M(q)=\E_q B_H/S\). Let \(p_M(q)\) be the probability
of a positive spin at a uniform even-column vertex under
\eqref{eq:joint}. This average over wirings need not describe a
typical individual cover. We compare the half-density point
and the first decision tie, defined when they exist by
\[
 \rho_M(\qb)=\tfrac12,\qquad
 \qd=\min\{q\ge0:p_M(q)=\tfrac12\},
\]
respectively. We use \(\qb\) as a reference point in the window.
It need not be a singularity of the limiting pressure.

\begin{mainthm}[The logarithmic scale]\label{thm:scale}
For \eqref{eq:parameters} and \(q\ge0\), as \(M\to\infty\)
uniformly in \(n\),
\begin{enumerate}
\item If \(q-\log M\to-\infty\), then \(\rho_M(q)\to0\) and
\(p_M(q)\to p_\bp\in(0.48959,0.48960)\), the even-column BP belief.
\item If \(q-\log M\to+\infty\), then \(\rho_M(q)\to1\) and
\(\liminf p_M(q)\ge 0.50821\).
\end{enumerate}
For all sufficiently large \(M\), the half-density point and
at least one decision tie exist. All of them lie at
\(q=\log M+O(1)\).
\end{mainthm}

\subsection{Inside the window}

Write \(q=\log M+y\). When varying the field we take a common
value \(\theta\) on the even columns and fix all other parameters.
The pressure per vertex and its two derivatives are
\begin{equation}\label{eq:pressure}
 P_M(y,\theta)=S^{-1}\log\E_{\rm u}[Z_H(\theta)e^{(\log M+y)B_H}],
 \qquad \nabla P_M=(\rho_M,p_M-\tfrac12).
\end{equation}
Half the sites are in even columns, giving the second coordinate.
All logarithms are natural.

\begin{mainthm}[Pressure and density levels]\label{thm:window}
Fix \(n\). For arbitrary finite real Ising parameters lifted
from the base, even allowing unequal even-column fields in
the pressure, \(P_M\) converges locally uniformly to \(P\)
given by \eqref{eq:var} below.
For any \(\delta>0\), uniformly on compact parameter sets where
\(\rho_M\le1-\delta\), the variance of \(B_H\) is at least
\(c_\delta S\) for all sufficiently large \(M\), with
\(c_\delta>0\). For every \(0<d<1\) the offset of the point
\(\rho_M=d\) converges to the unique minimizer
\[
 v(d,\theta)=\argmin_y\{P(y,\theta)-dy\}.
\]
This inverse density is locally Lipschitz in \(d\).
\end{mainthm}

The formula compares finite tables of strips with the pressures
of the plane and cylinders. Cutting and joining strips rules out
plateaux at interior densities but allows jumps.

\begin{mainthm}[Decision offsets]\label{thm:offset}
Fix \(n\) and the couplings and odd-column field in
\eqref{eq:parameters}. For all but at most countably many \(\theta\)
in a neighbourhood of \(\theta_0=\atanh(-2/5)\), the first and last
nonnegative decision ties, each minus \(\log M\), converge.
In particular \(\qd-\qb\) then converges.

For the same signs at weak coupling \(t=|\tanh J_e|\), fix
\(\tanh h_{\rm odd}\in(0,1)\). Denote the even-column fields
giving a tie for BP and for the one-sheet model by
\(\theta_{\rm B}\) and \(\theta_1\), respectively. At
\(\theta=\theta_{\rm B}-\alpha(\theta_{\rm B}-\theta_1)\),
\(0<\alpha<1\), every decision tie \(q_{\rm tie}\ge0\) satisfies
\begin{equation}\label{eq:offset}
 q_{\rm tie}-\qb=\log(2\alpha)+o(1)
\end{equation}
jointly as \(t\downarrow0\) and \(M\to\infty\), with arbitrary
relative rates. The error is uniform in \(n\)
and for \(\alpha\) in compact subsets of \((0,1)\).
\end{mainthm}

The countable exception in the first part may contain
\(\theta_0\). At the specific parameters of Theorem~\ref{thm:decision}
we have numerical evidence for a negative limiting difference,
but do not prove its sign or existence.
For sufficiently small \emph{fixed} coupling and large \(M\),
varying \(\alpha\) gives both orderings of \(\qd\) and \(\qb\)
by \eqref{eq:offset} (Section~\ref{sec:weak}).

\subsection{Relation to earlier work}

BP fixed points and Bethe stationarity are linked by the
variational description of Yedidia, Freeman and Weiss~\cite{yfw}.
Leisenberger, Knoll and Pernkopf~\cite[Conjecture 25]{lkp}
ask how frustration helps preserve convexity. We give a sufficient
condition for the edge-optimized free energy, with explicit
coupling bounds. The sign pattern is the fully frustrated square
lattice. Tindall, Sommers and Kappen~\cite[Eq.~(19)]{tsk} study
generalized BP on this lattice at zero field.

The correctness of binary decisions on a single cycle has a long
history~\cite{aji,weis}. Domke~\cite[Section 7]{domke} considers
training for a finite number of updates. Here all updates use
exactly the parameters of the target law. Our local bound uses
spin-product symmetries and conditioning on the outer boundary,
related to the linear programs of Cho and Sun~\cite[Lemma 6]{cs}.
The weak-coupling calculation uses loop calculus~\cite{cc,diagrams}.
The companion manuscript~\cite{errors} studies error exponents and
excess risk under noisy observations, including the five-edge
coefficient on finite grids. We rederive the term we need for
fixed fields on covers and count its dependence on face closure.

Vontobel's cover formula~\cite[Theorem 33]{vontobel} gives
the Bethe value as a limit superior of roots of mean partition
functions. For an Ising edge the two independent matchings to
its pair factor compose to one uniform matching of the endpoint
fibres. We give the count directly in this representation. Our earlier work~\cite{surfaces} uses
probabilities proportional to powers of \(Z_H\) and studies
the topology of short cycles. In \eqref{eq:joint} the exponent
of \(Z_H\) stays at one. The parameter \(q\) rewards returns
around specified faces.

There is a direct precedent for the scale of this reward.
D'Adda and Provero~\cite{dp} describe permutation holonomies on
faces in terms of branched coverings. For the spinless square
lattice with open boundary, Brahma and Krishnan~\cite[Sections
III--IV]{bk} use a weight with exponent \(2\Fix/g^2\) per
plaquette. Their transition at \(g^2\log M=2\) corresponds to
\(q=\log M\). A bounded spin energy per site can only change the
logarithm of the partition function by \(O(S)\). This observation
preserves the leading scale \(S\log M\) but leaves the entire
order-\(S\) pressure in \eqref{eq:pressure} undetermined.

\paragraph{Reading guide.}
Sections~\ref{sec:bethe}--\ref{sec:lattice} prove the finite
example. Section~\ref{sec:scale} gives the two outer regimes.
Sections~\ref{sec:strips}--\ref{sec:pressure} derive the window
pressure. The variance estimate in Section~\ref{sec:density}
can be read independently of the variational proof, using just
the marking rule in Section~\ref{sec:strips}. Sections~\ref{sec:decisions}
and~\ref{sec:weak} treat decision ties. Section~\ref{sec:num}
returns to the original parameters with a numerical experiment
and a conjecture.

\section{Convexity from frustrated squares}\label{sec:bethe}

We first give the uniqueness argument. It applies to graphs
without any translation symmetry. Write \(t_e=\tanh J_e\).
The message field on \(ij\), directed towards \(j\), updates by
\begin{equation}\label{eq:bp}
 u_{i\to j}^{\,\rm new}=\atanh\!\left(t_{ij}
       \tanh\!\left(h_i+\sum_{k\sim i,\ k\ne j}u_{k\to i}\right)\right).
\end{equation}
The site belief has mean \(\tanh(h_i+\sum_{k\sim i}u_{k\to i})\).
A finite field \(u\) represents the normalized positive binary
message proportional to \(\exp(u\sigma)\). Uniform messages
correspond to \(u=0\).

Let \(b_i\) be the binary distribution of mean \(m_i\), and write
\(\mathsf H\) for Shannon entropy using natural logarithms.
On consistent vertex and edge probability tables the Bethe
free energy is
\begin{equation}\label{eq:be}
 -\sum_i h_i m_i-\sum_{e=ij}J_e\E_{b_e}\sigma_i\sigma_j
 -\sum_e\mathsf H(b_e)+\sum_i(d_i-1)\mathsf H(b_i).
\end{equation}
Here \(d_i\) is the degree. Let \(F_h(m)\) be the minimum
of \eqref{eq:be} over edge tables with these vertex marginals.
The sign convention makes the Bethe log partition function
\(-\min F_h\).

\begin{theorem}[Fractional covering by negative squares]\label{thm:convex}
Suppose a finite simple graph has maximum degree at most four,
and \(1/3\le |t_e|\le1/2\) on each edge. Assign nonnegative
weights \(w_C\) to four-cycles with \(\prod_{e\in C}t_e<0\),
so that \(\sum_{C\ni e} w_C=1\) for each edge \(e\).
Then \(F_h''(m)\succeq\mu I\) throughout the open magnetization
box for an absolute \(\mu>0\). The unique minimizer is interior
and corresponds to the unique positive normalized BP fixed point.
\end{theorem}

\begin{proof}
\emph{The edge Hessian.}
For interior \(m\) the edge optimizer is positive and unique.
Indeed the edge objective is strictly convex along its feasible
interval, and entropy favours motion into the interval at its
ends. The optimizer has density proportional to
\(\exp(J_e\sigma_i\sigma_j+u_{i,e}\sigma_i+u_{j,e}\sigma_j)\).
The Hessian of the optimized edge objective is the inverse
covariance of the two spins, by differentiation of these natural
parameters with respect to the means. Put \(v_i=1-m_i^2\),
\(D=\operatorname{diag}(\sqrt{v_i})\), and write \(\epsilon_e=\sgn J_e\).
The covariance has sign \(\epsilon_e\) by the odds ratio.
Writing \(r_e\) for the absolute correlation, set
\[
 A_e=\frac{1+r_e^2}{1-r_e^2},\qquad
 B_e=\frac{2r_e}{1-r_e^2},\qquad c_e=\frac{1+t_e^2}{2|t_e|}.
\]
Adding the site entropies gives
\[
 D F_h''D=I+\sum_e E_e,\qquad
 E_e=\frac12\begin{pmatrix}
 A_e-1&-\epsilon_e B_e\\-\epsilon_e B_e&A_e-1
 \end{pmatrix}_{ij}.
\]
The subscript places the block at its two endpoints.
The constraint shared by adjacent edges is
\begin{equation}\label{eq:ratio}
 A_e^2-B_e^2=1,\qquad
 \frac{B_e}{A_e}=\frac{\sqrt{v_i v_j}}{c_e-\epsilon_e m_i m_j}.
\end{equation}
To see the second equality, flip the second spin if necessary.
Substituting the four probabilities with means \(m_i,\epsilon_e m_j\)
and covariance \(k=r_e\sqrt{v_i v_j}\) into the odds ratio
\(e^{4|J_e|}\) gives \(v_i v_j+k^2=2(c_e-\epsilon_e m_i m_j)k\).

\emph{The four-cycle estimate.}
For a negative square consider \(Q_C=I_4+2\sum_{e\in C}E_e\)
on its four coordinates. Since \(5/4\le c_e\le5/3\),
\[
 (c_e-\epsilon_e m_i m_j)^2-v_i v_j
       =(c_e^2-1)v_j+(m_i-\epsilon_e c_e m_j)^2
\]
implies \(v_i,v_j\ge 9B_e^2/16\) and \(1\le A_e\le5/3\).
The blocks extend continuously to the closed box.

For any real vector \(x\), choose an edge \(b=ij\) for which
\(\epsilon_b x_i x_j\le0\). Such an edge exists by the negative
sign product. In the quadratic form \(x^\top Q_C x\), the cross
term on \(b\) is then nonnegative. For a lower bound we omit this
term but keep the diagonal contribution \(d=A_b-1\) at both
endpoints. On the remaining three-edge path we take the most
negative cross terms, evaluating the form at \(|x|\) with
off-diagonals \(-B_e\).

Label the middle edge of the path \(0\) and its outer edges \(1,2\).
The two endpoint diagonals \(A_i+d\), \(i=1,2\), are positive.
Taking their Schur complement leaves a two-by-two matrix on
the middle vertices with off-diagonal
\(-B_0\) and diagonals
\[
 A_0-1+1/U_i,\qquad U_i=\frac{A_i+d}{1+d A_i}\ge1,\qquad i=1,2.
\]
Its determinant times \(U_1U_2\) is
\(1-(A_0-1)(2U_1U_2-U_1-U_2)\).
It suffices to show \(U_1+U_2<3\), since then the parenthesis
is less than \(3/2\).

Put \(s=A_1+A_2\). Concavity gives
\(U_1+U_2\le(s+2d)/(1+sd/2)\le s\), which settles \(s<3\).
For \(s\ge3\), the endpoint variances \(v,w\) of \(b\) satisfy
\[
 v+w\ge L=\frac9{32}(s^2-4),\qquad vw\ge L-1.
\]
Using \(|m_i m_j|\le1-(v+w)/2\) in \eqref{eq:ratio} yields
\[
 1-A_b^{-2}\ge\frac{L-1}{(8/3-L/2)^2}.
\]
For \(3\le s\le22/7\) the right side is at least
\(1152/10933>1-(19/20)^2\). For \(22/7\le s\le10/3\)
it is at least \(56448/292681>1-(9/10)^2\).
It follows that \(d>1/19\) on the first interval and \(d>1/9\)
on the second. The corresponding maxima of \((s-3)/(3s/2-2)\)
are \(1/19\) and \(1/9\). Thus \((s+2d)/(1+sd/2)<3\),
including on the boundary.
Compactness gives \(Q_C\succeq\mu_0 I_4\) for a common \(\mu_0>0\).

\emph{Assembly and stationarity.}
The total cycle weight at vertex \(i\) is \(d_i/2\). Hence
\[
 D F_h''D=\operatorname{diag}(1-d_i/4)+\tfrac12\sum_C w_C Q_C
       \succeq\min(1,\mu_0) I.
\]
Since \(D^2\preceq I\), this lower bound holds for \(F_h''\) as well.
With \(U_i^\circ=\atanh m_i\), marginalization and differentiation
give
\[
 U_i^\circ-u_{i,e}=\atanh(t_e\tanh u_{j,e}),\qquad
 \partial_i F_h=U_i^\circ-h_i-\sum_{e\ni i}(U_i^\circ-u_{i,e}).
\]
The summands in parentheses are bounded by \(|J_e|\) in absolute
value. The derivative therefore points outwards near each endpoint,
uniformly in the other coordinates. Continuity on the closed box
follows from the continuous endpoints of the feasible intervals
for the edge probabilities. Integrating the derivative bound and
taking limits rules out a boundary minimum. At stationarity
\(u_{i,e}\) is exactly the cavity field at \(i\) omitting \(e\).
Conversely the consistent edge beliefs from \eqref{eq:bp} have
the required odds ratio and give a stationary point. This proves
both assertions.
\end{proof}

Every elementary face of our lattice can be given weight \(1/2\).
The same is true in every flat cover. Uniqueness need not persist
on an arbitrary lift. For example, at zero field cross the sheets
only on negative edges of a two-sheeted cover. Flipping all spins
of the second sheet gives a positive four-regular model. At zero
magnetization the Hessian in the constant direction has eigenvalue
\(1-4t/(1+t)<0\) for \(t=1/2\). There are then two distinct
minimizers related by spin reversal. This comparison concerns
zero field, whereas Theorem~\ref{thm:decision} uses
\eqref{eq:parameters}.

\section{The finite lattice and its covers}\label{sec:lattice}

\subsection{Four messages and the basin of attraction}

Starting with uniform messages, the horizontal and vertical
contributions depend only on the parity of the sending column.
This is true on any cover by induction on the updates. Take
their hyperbolic tangents in the order \(z=(X_0,X_1,Y_0,Y_1)\),
numbered \(0,1,2,3\). For a list \(I\) of incoming indices set
\[
 b_i(z;I)=
 \frac{(5+a_i)\prod_{j\in I}(1+z_j)}
 {(5+a_i)\prod_{j\in I}(1+z_j)+(5-a_i)\prod_{j\in I}(1-z_j)},
 \qquad a_i=\begin{cases}-2&i\text{ even},\\4&i\text{ odd}.\end{cases}
\]
With repetitions retained, the update and beliefs are
\[
 I_0=(1,2,2),\quad I_1=(0,3,3),\quad I_2=(1,1,2),\quad I_3=(0,0,3).
\]
\begin{equation}\label{eq:update}
 \begin{aligned}
 \mathcal T_i(z)&=\epsilon_i(b_i(z;I_i)-1/2), &\epsilon&=(1,1,1,-1),\\
 p_0(z)&=b_0(z;(1,1,2,2)), &p_1(z)&=b_1(z;(0,0,3,3)).
 \end{aligned}
\end{equation}

\begin{lemma}\label{lem:iteration}
The iteration \(z_{k+1}=\mathcal T(z_k)\), \(z_0=0\), converges. Its fourth
and limiting beliefs lie in the intervals in Figure~\ref{fig:lattice}.
\end{lemma}
\begin{proof}
Put
\[
 c=10^{-15}(-112620460992147,205391452469207,
                  -6938101159611,-267788234414526).
\]
We give the rational tests and their error margins so that rounding
a fixed point is unnecessary. Write \(N_{ij}\) for the multiplicity
of \(j\) in \(I_i\). On the invariant box \([-1/2,1/2]^4\),
\[
 (D\mathcal T(z))_{ij}=\frac{\epsilon_i(1-4\mathcal T_i(z)^2)N_{ij}}{2(1-z_j^2)}.
\]
In the maximum norm \(\|D\mathcal T\|\le2\). The derivative is
\(20\)-Lipschitz, by the product rule using the bounds \(8\)
for the Lipschitz constant of \(1-4\mathcal T_i^2\), \(4/3\) for
\(1/(1-z_j^2)\), and \(16/9\) for its derivative.

Direct substitution gives
\[
 \|\mathcal T(c)-c\|_\infty<10^{-15},\qquad \|(D\mathcal T(c))^5\|_\infty<0.662.
\]
For \(\|z-c\|_\infty\le10^{-6}\), the distance from \(\mathcal T^j(z)\)
to \(c\) is at most \(2^j10^{-6}+(2^j-1)10^{-15}\).
Replacing the five derivative factors one at a time gives
\[
 \|D(\mathcal T^5)(z)\|_\infty
 \le 0.662+16\cdot20(31\cdot10^{-6}+26\cdot10^{-15})<0.70 .
\]
Moreover \(\|\mathcal T^5(c)-c\|_\infty\le31\cdot10^{-15}\). Thus \(\mathcal T^5\)
maps this ball into itself and has a unique fixed point there,
within \(10^{-11}\) of \(c\). Its image under \(\mathcal T\) is in the
same ball and also fixed by \(\mathcal T^5\), so it is fixed by \(\mathcal T\).

Here are the remaining arithmetic checks. Starting with
\(l=u=0\), repeat 64 times, using the old endpoints on the right,
\[
 (l,u)\leftarrow
 \frac1{10^{48}}\left(
 \left\lfloor 10^{48}\min(\mathcal T(l),\mathcal T(u))\right\rfloor,
 \left\lceil 10^{48}\max(\mathcal T(l),\mathcal T(u))\right\rceil\right).
\]
All operations are coordinatewise. Each row is monotone in its
inputs, decreasing for the last row, so this encloses the orbit.
The largest distance of either endpoint from \(c\) is less
than \(1.61\cdot10^{-8}\). This proves convergence of each of
the five subsequences to the same point. Evaluating \(p_i\)
at \(\mathcal T^4(0)\) and at \(c\pm10^{-11}\mathbf1\) gives the stated
intervals. Appendix~\ref{app:bp} supplies code for these checks.
\end{proof}

\subsection{A lower bound for the true marginal}

For a set \(A\) of sites put \(\chi_A=\prod_{i\in A}\sigma_i\).
Consider the 25 sites at distance at most three from \((0,1)\)
in the square grid. The twelve sites at distance three form the
rim \(B_0\). The remaining sites split into
\[
 C=\{(0,0),(0,2),(1,1),(-1,1)\},\qquad
 H_0=\{(x,y):|x|+|y-1|\le3,\ x+y\text{ odd}\}.
\]
There are nine sites in \(H_0\). Conditional on \(C\) and \(B_0\),
they are independent. Figure~\ref{fig:patch} shows this partition.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=.68cm,y=.58cm]
\foreach \i in {-3,...,3}{\foreach \j in {-3,...,3}{
 \pgfmathtruncatemacro{\k}{abs(\i)+abs(\j)}
 \ifnum\k<3
 \pgfmathtruncatemacro{\kk}{mod(abs(\k),2)}
 \ifnum\kk=0
 \draw[edge] (\i-1,\j)--(\i+1,\j);
 \ifodd\i \draw[neg] (\i,\j-1)--(\i,\j+1);
 \else \draw[edge] (\i,\j-1)--(\i,\j+1);\fi
 \fi\fi}}
\foreach \i in {-3,...,3}{\foreach \j in {-3,...,3}{
 \pgfmathtruncatemacro{\k}{abs(\i)+abs(\j)}
 \ifnum\k<4
 \ifnum\k=3 \node[nodept] at (\i,\j) {};
 \else\ifnum\k=1 \node[draw=sea,fill=sea,inner sep=2.6pt] at (\i,\j) {};
 \else\node[nodept,fill=ink] at (\i,\j) {};\fi\fi\fi}}
\draw[thin,sea] (.1,-1.1)--(.55,-1.57) node[below right,inner sep=.5pt,sea,font=\footnotesize] {\(o\)};
\node[nodept] at (5.0,1.7) {};
\node[fill=sea,inner sep=2.6pt] at (5.0,0) {};
\node[nodept,fill=ink] at (5.0,-1.7) {};
\node[anchor=west,align=left,font=\small] at (5.45,1.7) {Fix the 12 rim spins \(B_0\).};
\node[anchor=west,align=left,font=\small] at (5.45,0) {Enumerate the 4 spins in \(C\).};
\node[anchor=west,align=left,font=\small] at (5.45,-1.7) {Sum the 9 spins in \(H_0\) independently.};
\end{tikzpicture}
\caption{The conditional calculation at the root \(o=(0,0)\).
The patch is centred one step north of the root. Dashed edges
are negative. Conditioning on the rim leaves exactly the 36
displayed bonds in the calculation.}\label{fig:patch}
\end{figure}

For an even-column vertex \(o\) and independent fair signs \(a,b\)
embed the sites by
\begin{equation}\label{eq:patch}
                   (x,y)\longmapsto Q^{by}U^{ax}o .
\end{equation}
Projection to the base shows injectivity, since \(n\ge8\).
All edges incident on the thirteen inner sites are correct
when \(UQ=QU\).

\Needspace{14\baselineskip}
\begin{lemma}[A local inequality]\label{lem:cert}
There is a function
\begin{equation}\label{eq:cert}
 L=\frac{\sigma_{(0,0)}+\sigma_{(0,2)}}2+
     \sum_j \frac{w_j}{10^9}
                  (\overline\chi_{A_j}-\overline\chi_{D_j}),
 \qquad W_{\rm loc}=\sum_j |w_j|/10^9=1917.633172676,
\end{equation}
with the following properties. Each \(A_j,D_j\) is a list of
sets of at most three sites. For a list \(\mathcal L\),
\(\overline\chi_{\mathcal L}\) is the mean of \(\chi_A\) over
\(A\in\mathcal L\). Within each pair of lists the supports
are related by axis reflections and translations with even
horizontal displacement. With the couplings and fields of
\eqref{eq:parameters} on the patch, every rim assignment satisfies
\[
            \frac{1+\E[L\mid B_0]}2>0.50821 .
\]
\end{lemma}
\begin{proof}
We give the integer certificate in Appendix~\ref{app:local}.
Write \(a_x=-2\) for even \(x\) and \(a_x=4\) for odd \(x\),
using the column index as in \eqref{eq:update}. For any assignment
\(\xi\) of the four spins in \(C\) and the twelve rim spins, set
\[
 P_j^\pm=(5\pm a_{x_j})\prod_{i\sim j}(2\pm\epsilon_{ij}\xi_i),
 \quad j\in H_0,\quad \epsilon_{ij}=\sgn J_{ij}.
\]
Up to a common positive factor the conditional numerator for
a product \(\chi_A\) equals
\[
 \sum_{\xi_C}\chi_{A\setminus H_0}(\xi)
  \prod_{i\in C}(5+a_{x_i}\xi_i)
  \prod_{j\in H_0}\big(P_j^++(-1)^{\mathbf1_{j\in A}}P_j^-\big).
\]
The denominator is the expression for the empty product. These
identities follow by summing the nine independent spins. The
weights arise by writing the field and bond factors as multiples
of \(5+a_x\sigma\) and \(2+\epsilon_{ij}\sigma_i\sigma_j\).
Each list is a reflection orbit of size one, two or four, so
multiplying \eqref{eq:cert} by \(4\cdot10^9\) clears all coefficient
denominators. The minimum conditional value of \((1+L)/2\) over the
\(4096\) rim assignments is
\[
           \frac{111066923005483496060659}{218543513712340000000000}.
\]
The certificate was found by linear programming. Its verification
uses only the displayed sums and the integer list.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:decision}]
In a connected flat component, powers of \(U,Q\) act transitively.
Even horizontal shifts and arbitrary vertical shifts preserve the
parameters and act transitively within each column parity. Average
\eqref{eq:cert} over a uniform even-column origin and uniform
orientations in \eqref{eq:patch}. A change of support
\((x,y)\mapsto(\alpha x+u,\beta y+v)\), \(u\) even,
is absorbed by sending \(o\) to \(Q^{bv}U^{au}o\) and replacing
\((a,b)\) by \((a\alpha,b\beta)\). This preserves the averaging law.
Consequently every correction has mean zero. No reflection symmetry
of the quotient lattice is required. By Lemma~\ref{lem:cert} the
true even-column probability \(p\) exceeds \(0.50821\).

At an odd site the field is \(2J\), \(J=\atanh(1/2)\).
Even with the most adverse vertical neighbours the conditional
mean is at least
\(\tanh(J(\sigma_L+\sigma_R))=(2/5)(\sigma_L+\sigma_R)\),
where \(L,R\) denote the horizontal neighbours. Its mean is at least
\((4/5)(2p-1)\), giving the other strict lower bound in the table.
Lemma~\ref{lem:iteration} and Theorem~\ref{thm:convex} give the BP
claims. On each even-column site the midpoint of the fourth and
limiting BP probabilities is below \((0.52638+0.48960)/2=0.50799<p\).
Thus the fourth is closer to \(p\). Each changed decision costs
\(2p-1\) in expected loss.
Averaging over the two column parities gives \(p-1/2>0.00821\).
The argument applies to every component separately.
\end{proof}

\subsection{If some squares fail to close}

Write \(\bar p_H\) for the exact positive probability averaged
over the even-column sites of an arbitrary cover. For this
quantity we only need an estimate that vanishes with the
fraction of defective squares.

\begin{proposition}\label{prop:defect}
With \(d_H=1-B_H/S\) and the parameters \eqref{eq:parameters},
\[
                 \bar p_H\ge 0.50821-(144+432W_{\rm loc})d_H .
\]
The constant is a sufficient bound and is large.
\end{proposition}
\begin{proof}
The normalized Hamming distance between \(UQ\) and \(QU\)
is \(d_H\). By bi-invariance, exchanging adjacent letters
\(U^{\pm1},Q^{\pm1}\) costs at most \(d_H\) in disagreement
probability at a uniform site, or \(2d_H\) when starting uniformly
in the even columns. This holds also after any fixed word.
For each of the eighteen horizontal edges touching the interior
of \eqref{eq:patch}, at most four exchanges are needed. The
vertical edges are always correct. Thus the bad placements have
probability at most \(144d_H\). On a good placement the conditional
calculation applies. On a bad one the possible loss for \(L\)
is at most \(2(1+2W_{\rm loc})\).

For two supports related as in the preceding proof, one can take
\(|v|\le8\). Comparing the two placements requires at most
\(|xv|\le24\) exchanges per site in the product. The two products
therefore differ in expectation by at most \(2\cdot72\cdot2d_H\).
The first term of \eqref{eq:cert} still averages to
\(2\bar p_H-1\). Adding the two losses and dividing by two proves
the estimate.
\end{proof}

The argument also works for sufficiently small changes in the
two fields. In the finite conditional calculation all denominators
are positive, so the strict bound \(1/2\) persists uniformly over
the rim assignments. Only the translation and reflection rules
for the coefficients are needed in the averaging step.

\section{The scale on which the decision changes}\label{sec:scale}

There are two quite different comparisons to make. At small
closure reward we compare two annealed pressures and take
directional differences. At large reward we work directly with
the local inequality of Lemma~\ref{lem:cert}.

\subsection{Counting closed faces}

Let \(J_0\) bound the absolute couplings. Write \(\nu\) for the
law of the wiring under \eqref{eq:joint} at \(q=0\), and put
\(c_0=16J_0\). In particular \(d\nu/d\PP_{\rm u}=Z_H/\E_{\rm u}Z_H\).

\begin{lemma}\label{lem:factorial}
For every \(k\ge0\),
\[
 e^{-c_0k}\E_{\rm u}\binom{B_H}{k}\le
 \E_\nu\binom{B_H}{k}\le
 e^{c_0k}\E_{\rm u}\binom{B_H}{k}.
\]
\end{lemma}
\begin{proof}
Under the joint law at zero reward, condition on all spins.
Matchings are then independent across base edges, and each is
weighted by its edge interactions. After revealing some images,
suppose \(m\) outputs remain available. For a specified input,
interchanging any two proposed images bijects the completions and
changes their weight by a factor between \(e^{-4J_0}\) and
\(e^{4J_0}\). Thus the probability of a particular image lies
between \(e^{-4J_0}/m\) and \(e^{4J_0}/m\). The same holds for an
inverse image. For a specified set of \(k\) starts, partition the
event of closure according to the intermediate lifts along the
walks. Each consistent choice specifies at most \(4k\) distinct
images. Compare to the uniform law one exposure at a time and
sum. The estimates hold for every choice of the spins.
\end{proof}

Let \(W_M(q)=\E_{\rm u} e^{qB_H}\),
\(D_M(z)=\sum_{j=0}^M z^j/j!\), and let \(\mathfrak p(M)\) be the
number of partitions of \(M\).

\begin{lemma}[Spinless comparison on the torus]\label{lem:spinless}
For \(q\ge0\) and \(z=e^q-1\),
\begin{equation}\label{eq:spinless}
      D_M(z)^T\le W_M(q)\le\mathfrak p(M)D_M(z)^T .
\end{equation}
In particular \(S^{-1}\log W_M(\log M+y)=f(y)+O(\eta_M)\)
locally uniformly in \(y\), where
\begin{equation}\label{eq:spinlessf}
 f(y)=\max_{0\le r\le1}r(1+y-\log r)
 =\begin{cases} e^y&y\le0,\\1+y&y\ge0,\end{cases}
 \qquad
 \eta_M=\frac{\log(M+1)}M+\frac1{T\sqrt M}.
\end{equation}
\end{lemma}
\begin{proof}
Write \(w(g)=e^{q\Fix(g)}\) on the symmetric group
\(\mathfrak S_M\). Its mean is \(D_M(z)\), since a uniform
permutation fixes a specified ordered \(j\)-tuple of distinct
letters with probability \((M-j)!/M!\).
Expand \(w=\sum_\chi a_\chi\chi\) in irreducible characters.
The coefficients are nonnegative since \(\Fix\) is a character
and its nonnegative integer powers are tensor characters.
For \(d_\chi=\chi(1)\), we have \(a_\chi\le d_\chi D_M(z)\).

For clarity we give the torus calculation, a special case of
the character expansion for face weights~\cite{dp}. Orient all
faces consistently. Each edge variable occurs with opposite
orientations on its two sides. In the product of traces expand
each trace into matrix entries. Averaging a representation entry
and an inverse entry on an edge forces the two representations
to agree, identifies indices at their common endpoints, and
introduces \(1/d_\chi\), by matrix coefficient orthogonality.
Connectivity leaves one representation. The corners around each
vertex share one free index, giving \(d_\chi\) per vertex.
There are \(T\) vertices and \(2T\) edges. Thus
\[
                 W_M(q)=\sum_\chi(a_\chi/d_\chi)^T.
\]
The trivial character gives the lower bound. There are
\(\mathfrak p(M)\) conjugacy classes, giving the upper bound.

The partition generating function gives, for \(s>0\),
\(
 \log\mathfrak p(M)\le Ms+\sum_{j\ge1}1/[j(e^{sj}-1)]
 \le Ms+2/s
\).
Take \(s=M^{-1/2}\). At \(q=\log M+y\), Stirling's formula
for the \(j\)-th summand of \(D_M\), divided on the log scale
by \(M\), gives \(r(1+y-\log r)+O(\log(M+1)/M)\)
at \(r=j/M\), with value zero at \(j=0\). On compact \(y\)
intervals the maximizing \(r\) stays away from zero. Rounding it
and accounting for the \(M+1\) summands proves \eqref{eq:spinlessf}.
\end{proof}

\subsection{Outer bounds with spins}

Define \(\Phi_M(q)=S^{-1}\log\E_\nu e^{qB_H}\).
For \(q\ge0\) the two lemmas give
\begin{equation}\label{eq:Phi}
 q-\log M-c_0\le\Phi_M(q)\le
 A_M(q):=e^{c_0}(e^q-1)/M+3/(T\sqrt M).
\end{equation}
Indeed, expand \((1+z)^{B_H}\) and use the factorial moment
comparison with \(e^{c_0}z\) for the upper bound. For the lower
bound, \(\PP_{\rm u}(B_H=S)\ge(M!)^{-T}\) follows by taking the
top-degree limit in \eqref{eq:spinless}. Apply
Lemma~\ref{lem:factorial} with \(k=S\).

Since \(\Phi_M'=\rho_M\in[0,1]\) and \(\Phi_M\) is convex
and nonnegative, we have
\begin{equation}\label{eq:tails}
 \rho_M(q)\le A_M(q+1),\qquad
 1-\rho_M(\log M+u)\le\frac{A_M(\log M)+c_0}{u}\quad (u>0).
\end{equation}
The first bound uses the right secant of length one, the second
the left secant from \(\log M\). In particular, for fixed
\(\lambda\ge0\),
\[
 \lim_{M\to\infty}\frac{\Phi_M(\lambda\log M)}{\log M}
                  =(\lambda-1)_+ .
\]
For \(\lambda>1\) the upper bound follows by integrating the
slope bound one from \(\log M\). These statements hold uniformly
in the fields and the side length. They do not yet determine the
magnetization.

\subsection{Recovering the BP decision below the window}

Define \(P_{\rm B}(\theta)=-T^{-1}\min_m F_h(m)\) on the base.
The following elementary estimate suffices in place of a
higher-order expansion of the cover average.

\begin{lemma}\label{lem:types}
For bounded couplings and fields, uniformly in the side length,
\[
 \left|S^{-1}\log\E_{\rm u} Z_H-P_{\rm B}(\theta)\right|
                     \le C\frac{\log(M+1)}{M}.
\]
\end{lemma}
\begin{proof}
This is a direct counting version of the graph-cover
characterization~\cite{vontobel}. Specify the empirical binary
tables \(b_i,b_e\) on the fibres and their matched pairs.
Write \(\binom M{Mb}\) for a multinomial coefficient.
A consistent table with integer counts contributes
\[
 \prod_i\binom M{Mb_i}
 \prod_{e=ij}\frac{\binom M{Mb_e}}
                    {\binom M{Mb_i}\binom M{Mb_j}}
 \exp\left\{M\left(\sum_i h_i m_i+
               \sum_e J_e\E_{b_e}\sigma_i\sigma_j\right)\right\}.
\]
The first product chooses the spins. The second is the product
of the matching probabilities. Its logarithm together with the
other terms equals \(-M\) times \eqref{eq:be}, up to
\(O(T\log(M+1))\). There are at most \((M+1)^{10T}\) tables.
For a lower bound round each optimal vertex probability to the
nearest multiple of \(1/M\). On an edge the feasible interval
for the \(++\) cell is
\([\max(0,p_i+p_j-1),\min(p_i,p_j)]\).
Project the optimal cell to the new interval and round there.
All cells change by \(O(1/M)\). The modulus of continuity of
\(-x\log x\) bounds the resulting entropy cost by
\(O(T\log(M+1)/M)\). The constants use only the degree bound
and the parameter bounds.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:scale}]
The density assertions follow from \eqref{eq:tails}.
Let \(P_M^q(\theta)=S^{-1}\log\E_{\rm u}[Z_H e^{qB_H}]\).
In a fixed neighbourhood of \(\theta_0\), the last lemma and
\eqref{eq:Phi} imply
\[
 |P_M^q-P_{\rm B}|\le C\log(M+1)/M+A_M(q).
\]
Theorem~\ref{thm:convex} implies that the minimizer of \(F_h\)
is \(1/\mu\)-Lipschitz in the field vector in Euclidean norm.
Indeed subtract the two stationarity equations and use strong
monotonicity. Thus \(P_{\rm B}'\), the sum of the even-column
BP magnetizations divided by \(T\), is \(1/(2\mu)\)-Lipschitz
in \(\theta\). At \(\theta_0\) this derivative equals
\(p_\bp-1/2\). For a convex function within \(\delta\) of
\(P_{\rm B}\), the two secants of length \(\sqrt\delta\)
bound the derivative error by \(O(\sqrt\delta)\) in the interior
when \(\delta\) is small. Apply this to \(P_M^q\), whose derivative
is \(p_M(q)-1/2\). This proves the low-reward assertion.

For the other side, average Proposition~\ref{prop:defect}
over the cover law and use \eqref{eq:tails}. In fact, for some
fixed \(L\), the low-reward derivative is strictly negative
for all \(0\le q\le\log M-L\), and the high-reward derivative is
strictly positive for all \(q\ge\log M+L\), once \(M\) is large.
The strict signs hold throughout a small common neighbourhood
of \(\theta_0\), by the Lipschitz bound and the finite conditional
calculation. Continuity in \(q\) gives a decision tie and confines
every tie to the window. For \(M\ge2\), both \(B_H=0\) and \(B_H=S\)
are possible. To achieve zero, take horizontal matchings equal
to the identity and vertical ones alternating by column between
the identity and a cyclic shift by one. The density is therefore
strictly increasing from zero to one on the real line, so its
half-density point is unique and obeys the same window bound.
\end{proof}

\section{A finite count for marked strips}\label{sec:strips}

From here through Section~\ref{sec:decisions} the base is fixed.
We return to arbitrary finite fields and couplings on the base,
except when explicitly referring to \eqref{eq:parameters}.

The next three sections link the geometry of squares to the
two thresholds. Here we group marked squares into horizontal
strips and count wirings using a finite table. Section~\ref{sec:pressure}
shows how these tables and the spin pressures on the plane and
cylinders determine the limiting pressure. Section~\ref{sec:density}
uses reversible splits and joins of strips to show why an interior
closure density cannot persist over an interval of rewards.

\subsection{The marking rule}

Counting covers with a prescribed set of closed squares would
require checking that every other square fails to close. We
avoid these exclusions by marking a subset of the closed squares.
For \(z=e^q-1>0\), expand
\[
 e^{qB_H}=(1+z)^{B_H}
     =\sum_{\cA\subseteq\{i:UQi=QUi\}}z^{|\cA|}.
\]
A marked square must close. An unmarked square is unrestricted.
Summing also over the wiring and spins gives
\begin{equation}\label{eq:marked}
 \cZ_M(z)=(M!)^{-2T}\sum_{U,Q,\sigma}
       \sum_{\cA\subseteq\{i:UQi=QUi\}} z^{|\cA|}e^{E_H(\sigma)} .
\end{equation}
Thus \(\cZ_M(z)=\E_{\rm u}[Z_H(1+z)^{B_H}]\). At \(z=M e^y\)
the effective reward is \(\log(1+M e^y)\), within \(O(1/M)\)
of \(\log M+y\) on compact intervals. The error in the pressure
per site is at most this difference.

Regard each vertical edge as an object indexed by its lower
endpoint \(i\). If \(i\in\cA\), draw an arrow to the edge at
\(Ui\). Since \(UQi=QUi\), the upper endpoints follow
the same eastward step as the lower endpoints. These arrows
decompose the vertical edges into directed paths
and cycles, called horizontal strips. A path of length \(\ell\)
contains \(\ell\) vertical edges and \(\ell-1\) marks, including
the case \(\ell=1\). A cycle has as many marks as vertical edges.
If the number of paths is \(s\), then
\begin{equation}\label{eq:markcount}
                           |\cA|=TM-s.
\end{equation}
A missing mark ends the path even if the corresponding face
happens to close (Figure~\ref{fig:strips}, left).

\begin{figure}[!hb]
\centering
\begin{tikzpicture}[x=.94cm,y=.81cm,font=\footnotesize]
\foreach \i in {0,1,2,3,4,5,6}{
 \draw[edge] (\i,0)--(\i,1);
 \ifnum\i<6\draw[dir,shorten >=3pt] (\i,1)--(\i+1,1);\draw[dir,shorten >=3pt] (\i,0)--(\i+1,0);\fi}
\foreach \i in {0,1,3,4,5}{
 \draw[fill=sea!12,draw=none] (\i+.05,.07) rectangle (\i+.95,.93);
 \node[sea] at (\i+.5,.5){\(\bullet\)};}
\foreach \i in {0,...,6}{
 \node[nodept] at (\i,0){};\node[nodept] at (\i,1){};}
\draw[neg] (2.5,-.18)--(2.5,1.18);
\node[anchor=south,rust] at (2.5,1.2){cut};
\node[sea] at (1,-.48){length 3};
\node[sea] at (4.5,-.48){length 4};
\begin{scope}[shift={(8.6,-.5)}]
\foreach \i in {0,1,2,3,4}{
 \draw[accent] (\i,0)--(\i,2);
 \foreach \j in {0,1,2}{
 \ifnum\i<4\draw[dir,shorten >=3pt] (\i,\j)--(\i+1,\j);\fi
 \node[nodept] at (\i,\j){};}}
\foreach \j in {0,1,2}{
 \draw[edge] (-.44,\j)--(0,\j);
 \draw[edge] (4,\j)--(4.44,\j);}
\foreach \i in {0,1,2,3}{
 \foreach \j in {0,1}{\node[sea] at (\i+.5,\j+.5){\(\bullet\)};}}
\node[sea] at (2,-.45){columns of height 3};
\end{scope}
\end{tikzpicture}
\caption{A dot marks a chosen return. On the left even the face
at the cut closes, but it is unmarked. The two paths can therefore
be paired with their upper rows independently. On the right the
marks continue around two entire horizontal orbits. Their common
vertical segments move east as columns.}\label{fig:strips}
\end{figure}

\subsection{Two cutoffs}

Fix positive integer cutoffs \(K\) for horizontal length and \(V\)
for vertical height. Let \(\cR_{M,V,K}(z)\) denote the part of
\eqref{eq:marked} satisfying the following restrictions.
\begin{enumerate}
\item Each horizontal path has length at most \(K\).
\item Keep only the vertical edges in horizontal cycles. On the
full vertex set they form directed vertical paths of height at
most \(V\), with no vertical cycles. We call these paths
\emph{columns}. Height counts vertices, including singletons.
\end{enumerate}
Since \(U\) acts on the retained edges by an automorphism,
it sends each column to a column of equal height, preserving
the order (Figure~\ref{fig:strips}, right). The top vertex of
each column is the lower endpoint
of one of the discarded vertical edges. The bottom vertex is
the upper endpoint of another. We now record precisely how to
put those edges back.

\paragraph{The tables.}
Think of an eastward step as a transition between column types.
The table records how often each transition occurs. Tags at the
tops and bottoms of columns record where the short horizontal
paths attach.

A word \(w\) for a horizontal path gives its starting lower
base coordinate, length \(\ell\le K\), and the sequence of
\(\ell\) pairs of spins at its lower and upper endpoints.
A tag \((w,j)\) indicates position \(1\le j\le\ell\).
A column type \(i\) specifies a starting base coordinate, height
at most \(V\), spin string, and two tags. The top tag agrees
with the lower coordinate and spin in its word, and the bottom
tag with the upper coordinate and spin.

Use nonnegative counts per sheet \(m_i\) for columns, \(t_w\)
for words, and \(d_{ij}\) for eastward transitions of columns.
Three consistency conditions define the rational polytope
\(\mathcal P_{V,K}\). They account for every vertex, match the
two sides of each path and balance the eastward flow.
\begin{itemize}
\item At each base vertex the column counts, with multiplicity
of visits, sum to one.
\item For each \(w,j\), the counts of top tags and of bottom
tags equal \(t_w\) separately.
\item The outgoing and incoming totals at \(i\) both equal \(m_i\).
A transition has zero count unless heights are equal and the
second column starts one step east of the first. For each tag
separately, a nonfinal position must advance to the next position
of the same word. A final position must advance to position one
of some word.
\end{itemize}
In particular this description permits a path that goes once
round an orbit and has exactly one missing mark. The polytope
is compact and contains the table of height-one columns,
length-one paths and all spins positive.

Write \(v=(m,d,t)\) and \(s(v)=\sum_w t_w\).
The energy per sheet \(\mathcal E(v)\) is linear. Sum the fields
and the vertical bonds internal to columns against \(m\), all
horizontal bonds between successive columns against \(d\), and
the remaining vertical bonds against \(t\), counting each pair
in each word once.

\begin{lemma}[Exact count]\label{lem:table}
The contribution of any \(v\in\mathcal P_{V,K}\) with \(Mv\)
integral to \(\cR_{M,V,K}(z)\) is
\begin{equation}\label{eq:table}
 (M!)^{-T}\frac{\prod_i(Mm_i)!}{\prod_{ij}(Md_{ij})!}
 \prod_w(Mt_w)!\ z^{M(T-s(v))}\exp\{M\mathcal E(v)\}.
\end{equation}
\end{lemma}
\begin{proof}
Assigning the labels to the columns gives
\((M!)^T/\prod_i(Mm_i)!\) choices. There is no rotation factor
because columns have a first vertex. The eastward bijections
with the prescribed transition counts contribute
\(\prod_i(Mm_i)!^2/\prod_{ij}(Md_{ij})!\), by partitioning
both sides by type and then matching. For each word, choose
a bijection between the two sets of first positions and extend it
eastward throughout the word. This fills all remaining
vertical edges. Mark the internal steps of the words and all
steps on the horizontal cycles of edges internal to columns.
The resulting path count is \(Ms(v)\). The marks recover the
columns, words and tags uniquely, so this construction counts
each marked configuration once. Insert the normalization from
\eqref{eq:marked}.
\end{proof}

Put \(g(u)=u\log u-u\) for \(u>0\), \(g(0)=0\), and define
\begin{align}
 l(v;y)&=1+
 \frac{\sum_i g(m_i)-\sum_{ij}g(d_{ij})+\sum_w g(t_w)
                        +\mathcal E(v)}{T}
          +\left(1-\frac{s(v)}T\right)y,\label{eq:objective}\\
 L_{V,K}(y)&=\max_{v\in\mathcal P_{V,K}}l(v;y).\label{eq:finite}
\end{align}
All terms of order \(M\log M\) cancel in \eqref{eq:table}
at \(z=M e^y\). Consequently
\begin{equation}\label{eq:restricted}
        \lim_{M\to\infty} S^{-1}\log\cR_{M,V,K}(M e^y)=L_{V,K}(y).
\end{equation}
For the lower bound approximate by a rational table, repeat
an integral multiple of it and fill the remainder with the
height-one all-positive table. For the upper bound, the total
number of entries is \(\exp(O_n(V+K))\). The logarithm of the
number of possible tables and the sum of the Stirling errors
are both \(o(M)\) even if \(V,K\le 2\sqrt{\log M}\).
We will use this uniform version of the upper bound only.

\section{The pressure in the window}\label{sec:pressure}

What can a cutoff in both directions miss? A region in which
almost every face closes can retain a period in one direction.
The spin pressure there must allow cylinders as well as the
plane. The next result shows that these possibilities suffice.
The finite tables describe the part with many cuts. The almost
flat remainder has few cuts, yet throwing away even a sublinear
number of matches can cost order \(M\) in the logarithm.
The key step is to complete the finite tables so that the
extra choices cancel this cost.

\subsection{The flat contribution}

Regard the base parameters as \(n\)-periodic parameters on
\(\Z^2\). Define \(\pf\) as the supremum of the following spin
pressures per site.
\begin{itemize}
\item On the plane use squares of side \(nL\) and let \(L\to\infty\).
\item For every \(0\ne w\in n\Z^2\), use the cylinder
\(\Z^2/\langle w\rangle\). Write \(w=g_0 v\) with \(v\) primitive
and \(g_0>0\), and complete \(v\) to an integer basis \((v,d)\).
Use one period \(g_0\) in direction \(v\) and length \(nL\) along
\(d\), and let \(L\to\infty\).
\end{itemize}
Free boundary conditions are used at the cut edges. Each
limit exists. Indeed, tile a larger box by fixed smaller boxes
and a remainder. Cutting an interaction changes the log partition
function by at most \(J_0\). The cut cost per site is bounded by
a constant times the reciprocal side length of the small box,
or the reciprocal axial length on the cylinder, plus a constant
times the remainder fraction. For a cylinder the constant may
depend on \(w,d\), since the coordinate steps in that basis are
fixed. First send the large box size to infinity and then the
small box size. This also proves invariance under a bounded shift
of the origin and under closing the ends periodically. Changing
the complementary basis vector just reverses the axis or shifts
the rows round the cylinder.

\Needspace{10\baselineskip}
\begin{theorem}[Window variational formula]\label{thm:formula}
For fixed \(n\), the limit in Theorem~\ref{thm:window} is
\begin{equation}\label{eq:var}
 \boxed{\displaystyle
 P(y,\theta)=\max\left\{1+y+\pf,\quad
                          \sup_{V,K\ge1} L_{V,K}(y)\right\}.}
\end{equation}
The spin terms in both entries use the given fields. Convergence
is locally uniform in the reward offset and the parameters.
\end{theorem}

\begin{proof}[Lower bound and equicontinuity in Theorem~\ref{thm:formula}]
The lower bound by each \(L_{V,K}\) follows from
\eqref{eq:restricted}. For \(1+y+\pf\), make a single connected
flat component approximating a chosen candidate. On the plane use periods \(nL\) in both
directions, giving \(m=L^2\) sheets. On a cylinder take periods
\(w,nLd\), giving \(m=(g_0/n)L\) sheets. In each case choose the
largest such \(m\le M\), and fill the remaining \(k=M-m\) sheets
by separate copies of the base. Thus \(k=O(\sqrt M)\).
Mark every face. The covering automorphism group of the large
component has order at most \(m\), since the image of a single
point determines a covering automorphism. For large \(M\),
labelling the fibres gives a contribution at least
\[
 (M!)^{-T}z^{TM}Z_{\rm large} Z_{G_n}^k/(m k!)
\]
to \(\cZ_M(z)\) at \(z=M e^y\). Taking logarithms and dividing
by \(S\) gives \(1+y+\pf\) as a lower bound.

In \eqref{eq:pressure} the derivative in \(y\) is the expected
closure density. Derivatives in the Ising parameters are expectations
of normalized sums of spins or spin products. These uniform bounds
give equicontinuity, so a pointwise upper bound suffices.
\end{proof}

\subsection{An entropy bound for almost flat regions}

For a vertex set \(D\), let \(Z_D\) use the induced graph with
all crossing edges removed.

\begin{lemma}\label{lem:flat}
Consider a sequence of lifts and vertex sets \(D\) with \(o(M)\)
boundary edges and \(o(M)\) points of \(D\) at which \(UQ\ne QU\).
For every fixed integer \(j\), assume that only \(o(M)\) points
of \(D\) belong to flat connected components of the full lift
of size at most \(j\). Then
\begin{equation}\label{eq:flat}
                     \log Z_D\le |D|\pf+o(M).
\end{equation}
\end{lemma}
\begin{proof}
For any fixed radius all but \(o(M)\) points of \(D\) have
balls of that radius inside \(D\) on which all required
interchanges of east and north steps are valid. This follows
by enlarging the exceptional set by a fixed radius, also for
inverse steps. For bounded words we may therefore collect steps
in a fixed order. A relation at the root is a displacement
\((a,b)\) for which \(U^a Q^b\) returns to the root. Every
relation belongs to \(n\Z^2\).

Two independent bounded relations occur at only \(o(M)\) roots.
Indeed if the absolute determinant is \(D_0>0\), both coordinate
periods \(D_0\) follow by integer combinations. The image of
the square of indices \(0,\ldots,D_0-1\) is then closed under
all steps, hence is a bounded flat component. The radius required
for these operations depends only on the original length bound.

Fix \(\eps>0\). Choose a plane box for which the boundary
fraction and the pressure error are less than \(\eps\).
Take a relation length bound covering all differences of
its sites and the neighbouring steps. Without a nonzero
relation of this length or less, use the plane box. Otherwise
choose a shortest nonzero period \(w\) with a fixed sign
convention. For each of the finitely many possibilities choose
a cylinder box of the same accuracy. Exclude roots with two
independent relations up to the larger bounds needed for these
boxes. Parallel relations in that range are multiples of \(w\),
by division with remainder and minimality. Thus the chosen box
embeds, with its internal bonds, at each remaining root.
All radii can be fixed before taking \(M\to\infty\). The class
of roots of each box type is invariant up to \(o(M)\) points
under each required displacement, since testing the short
relations commutes with any fixed shift off the enlarged
exceptional set.

For such a class \(C\), let \(F\) be the set of representative
displacements in its box. Each point of \(C\), up to \(o(M)\)
exceptions, belongs to \(|F|\) of the boxes rooted at \(C\):
each displacement acts by a permutation. For any spin law the
entropy of the spins in \(C\) is bounded above by the sum of
the box entropies divided by \(|F|\), plus \(o(M)\). To see
this, order all sites, expand each box entropy by the chain
rule, and add all preceding spins in \(C\) to the conditioning
sets for sites of \(C\). Discard nonnegative terms for the
other sites. Each exceptional site costs at most \(\log 2\).
The field energies have the same multiplicity and the two
oriented bond energies have only a boundary fraction of missing
terms. Edges between different classes number \(o(M)\).
For the Gibbs law on \(D\), use entropy subadditivity over
the classes and bound each box entropy plus expected energy by
the box log partition function. This gives
\(\log Z_D\le |D|\pf+O(\eps M)+o(M)\). Send \(\eps\) to zero.
\end{proof}

\subsection{Separating the columns from the almost flat region}

\begin{proof}[Proof of the upper bound in Theorem~\ref{thm:formula}]
We first discard configurations with too many small components.
Cutting along short horizontal paths then separates the retained
columns \(R\) from an almost flat region \(D\). We bound the spin
contribution on \(D\) by Lemma~\ref{lem:flat} and complete \(R\)
to an \(m\)-sheeted cover counted by a finite table. Finally we
show that no limiting fraction \(m/M\) can improve on the larger
of the two terms in \eqref{eq:var}.

\subsubsection*{Small components and the horizontal cutoff}
Take a subsequence realizing the upper limit at \(z=M e^y\).
We will use a factor \(e^{o(M)}\) only when its logarithm,
including the cost of choosing the data that specify it, is
sublinear. First \(\log\cZ_M(z)=O(M)\) by the spinless bound
and the bounded energy per site. For \(0\le l\le M\), at the
same \(z\) we also have \(\cZ_l(z)\le\exp(O(M))\), because
\(D_l(z)\le e^z\). We take \(\cZ_0=1\).

For fixed \(j\), the contribution of configurations having
at least \(k\) components of \(j\) sheets is at most
\[
 \frac{1}{k!}\left(\frac{l!(j!)^k}{M!}\right)^T
         \cZ_j(z)^k\cZ_l(z),\qquad l=M-kj .
\]
Choose the \(k\) components, split the labels at each vertex,
and insert the matching normalizations. This may overcount
configurations with extra such components. Since
\(\cZ_j(z)\le C_j M^{Tj}\) and
\(M^{M-l}l!/M!\le e^M\), the bound is
\(e^{O_j(M)}/k!\). We can discard the contribution with
\(k\ge M/\sqrt{\log M}\). By letting the upper bound on \(j\)
grow sufficiently slowly, we can assume that only \(o(M)\)
vertices lie in components of any fixed bounded size.

Group the remaining sum by the counts of horizontal paths
of each length. The number of profiles is at most the sum of
the partition numbers up to \(TM\), hence \(e^{o(M)}\).
Restrict to the largest contribution. Pass to a subsequence
on which, for each fixed length, the number of vertical edges
in paths of that length divided by \(M\) has a limit. These
limits sum to at most \(T\). Choose \(K\to\infty\) sufficiently
slowly, \(K\le\sqrt{\log M}\), so that the sum up to \(K\)
of the normalized counts tends to the sum of their limits.
Call these paths short. Two consequences are important.
\begin{enumerate}
\item Any \(o(M)\) short paths have total length \(o(M)\).
Indeed truncate first at a fixed length and then use the small
tail of the convergent sum.
\item The number \(b\) of paths longer than \(K\) is \(o(M)\),
by the bound \(TM/K\).
\end{enumerate}
Horizontal cycles of every length are kept separate. Choose
\(V\to\infty\) with \(V\le\sqrt{\log M}\) and \(Vb=o(M)\).

\subsubsection*{The vertical decomposition}

Let \(L\) be the set of vertical edges outside short paths.
They define a partial permutation \(Q_L\) on all vertices.
In each long path delete its last vertical edge to form \(L_0\),
or its first to form \(L_1\). Do not delete any edges on horizontal
cycles. The permutation \(U\) is an isomorphism of the directed
graphs of \(Q_{L_0}\) and \(Q_{L_1}\), shifting the base coordinate
one step east. This follows by following the marks from the first
set of edges onto the second. In particular a vertical path,
including an isolated vertex, moves to one of equal height.

Keep those vertical paths in \(Q_L\) of height at most \(V\)
which meet neither deletion set. Write \(R\) for their vertices,
\(D\) for the remaining vertices. The part on \(D\) consists of
vertical cycles and \(p\le S/V+2b=o(M)\) vertical paths.
The columns on \(R\) are intact on both sides of the isomorphism.
The number \(r\) of columns sent from \(R\) into \(D\) equals
the number entering \(R\) from \(D\). In fact \(r\le3b\).
An intact tall path or cycle cannot correspond to a kept
column, and at most \(2b\) affected components produce at
most \(3b\) paths on either side. Hence at most \(2Vr\)
horizontal edges and \(2p\) vertical edges cross the boundary.
At most \(p+b\) points of \(D\) lack a mark. This verifies the
hypotheses of Lemma~\ref{lem:flat}.

Call a short path bad if at least one of its vertical edges
has an endpoint in \(D\). All others are good. Write \(s_b,s_g\)
for their respective counts. At most \(p\) lower and \(p\)
upper slots in \(D\) are available to short paths. Thus
\(s_b\le2p\) and the total length of the bad paths is \(o(M)\).
Every internal horizontal step of a good path stays in \(R\).

\subsubsection*{Counting the discarded part}

A loss of a factor \(M\) at each of \(o(M)\) positions can
change the pressure. We therefore keep the powers of \(M\)
in the next count. For nonnegative counts \(a_i\) of objects
with positive integer heights \(h_i\), at most \(O_n(1)\)
types per height, we use
\begin{equation}\label{eq:sparse}
 \sum_i a_i=u=o(M),\quad \sum_i h_i a_i=O(M)
      \quad\Longrightarrow\quad \prod_i a_i!\ge M^u e^{-o(M)} .
\end{equation}
For \(u>0\), comparison with probabilities proportional to
\(\exp(-u h_i/M)\) bounds the entropy of \(a_i/u\) by
\(\log(CM/u)+O(1)\). Use \(a!\ge(a/e)^a\) and
\(u\log(M/u)=o(M)\). Counts of the stated kind have
\(e^{o(M)}\) profiles by the coloured partition bound, obtained
by taking a fixed power of the partition generating function.
Choosing an unordered set of \(o(M)\) positions among \(O(M)\)
also costs \(e^{o(M)}\).

For this count a vertical path type specifies just the starting
base vertex and height. We temporarily drop the spin strings and
tags from the column types. A vertical cycle type specifies the
horizontal base coordinate and length. Before entering any spins,
the number of assignments of \(Q_L\), including the global
matching normalization, is
\[
               \frac{(M!)^{-T}}{\prod_i m_i!\prod_C a_C},
 \qquad a_C=|C|/n .
\]
Here \(m_i\) are integer counts, and \(C\) runs over vertical
cycles. Temporarily give every object an index and each cycle
a starting point over row zero. Assign labels, then divide out
the index permutations and the \(a_C\) possible rotations.
Subsequent choices can be counted with indices and starting
points because all such representations are included.
Splitting the counts by \(R,D\) gives separate factorials
after choosing the retained objects. Specifying the two sets
of \(b\) deletions costs \(e^{o(M)}\).

Fix the partial horizontal correspondence within \(R\).
On \(D\) the two deleted graphs each have \(p+b\) vertical
paths, since the number of paths is the number of vertices
minus the number of edges. Thus the remaining path
correspondences have at most \((TM)^{p+b+r}\) choices.
The cycle correspondences require more care. There may be
linearly many vertical cycles. If \(u_i\) are the counts of
uncut source cycles by type, the corresponding target counts
agree after the eastward shift. The number of choices is
\(\prod_i u_i!\) times the product of the source rotation
factors for the uncut cycles. Both products are bounded by the
respective denominators from the assignment of \(Q_L\).
Using \eqref{eq:sparse} for the \(p\) paths in \(D\) leaves
at most \(M^{b+r}e^{o(M)}\) after these cancellations.

For the bad short paths, record their upper and lower slots
and starts. The total number of these slots is \(o(M)\), so
the masks cost \(e^{o(M)}\). With \(U\) given, pairing the
starts costs at most \((TM)^{s_b}\), the internal positions
being forced. Sum the spins in \(D\) by Lemma~\ref{lem:flat}.
Interactions across the boundary and along the discarded short
paths cost only \(o(M)\) in the logarithm. The spin bound is
uniform over completions in the selected class, by applying
the lemma to a maximizing sequence before relaxing the
remaining constraints.

Write \(m_i^R\) for the retained column counts and \(W_R\)
for the sum of the remaining spin weights over partial data
on indexed columns. These data consist of the partial horizontal
correspondence, the good paths with their cut positions, the free
slots, and the spins on \(R\). The largest contribution, up
to the subexponential choices just counted, is bounded by
\begin{equation}\label{eq:partial}
 e^{|D|\pf+o(M)}\frac{z^{TM-s_g}M^r}{(M!)^T\prod_i m_i^R!}\,W_R .
\end{equation}
Indeed the actual power of \(z\) is \(TM-s_g-s_b-b\).
Since \(z=Me^y\), the missing powers \(s_b+b\) cancel the
corresponding matching counts up to \(e^{o(M)}\).
The few scalar counts in this grouping each have \(O(M)\)
possible values.

\subsubsection*{Completing the retained part}

For each height and starting row, pad the counts of retained
columns at the \(n\) horizontal coordinates to their maximum.
The sum of absolute discrepancies between successive counts
is at most \(2r\), by the partial correspondence. Hence this
adds \(O_n(r)\) columns and \(O_n(Vr)=o(M)\) sites. The original
counts of vertices in \(R\) over any two base sites differ by
\(o(M)\), since \(o(M)\) edges cross the boundary and the
base is fixed and connected. The padded counts now agree along
each row. Add singleton columns row by row to give \(m\ge1\)
sheets over every site, with \(Tm=|R|+o(M)\). Let \(a\) be
the total number of added columns and \(m'_i\) the final counts.
Set the new spins to \(+1\).

There are \(r+a\) missing horizontal correspondences. Complete
them by arbitrary bijections of the prescribed starting location
and height. By \eqref{eq:sparse} this gives at least
\(M^{r+a}e^{-o(M)}\) choices. The internal vertical edges of
columns now lie in horizontal cycles and receive all their
marks. The internal steps of good short paths have not changed.
The remaining upper and lower slots balance on every base edge
because each fibre now has the same size and the existing
vertical edges form partial bijections. Match the \(u=o(M)\)
free pairs of slots as unmarked paths of length one. This
gives at least \(M^u e^{-o(M)}\) choices. The new mark count
is \(Tm-s_g-u\). The added terms of the spin energy are \(o(M)\).

On indexed columns place the original objects at fixed indices.
Recording the added correspondences and slots as masks in the
completed configuration recovers the partial data, with at most
\(e^{o(M)}\) choices of masks. An unmarked square that happens
to close causes no ambiguity because only the marks determine
where the paths end. Counting labels with the new column
factorials gives
\[
 \cR_{m,V,K}(z)\ge
 \frac{e^{-o(M)} W_R M^{r+a+u}z^{Tm-s_g-u}}{(m!)^T\prod_i m'_i!}.
\]
Since \(\prod m'_i!/\prod m_i^R!\le (TM+o(M))^a\),
\eqref{eq:partial} is at most
\begin{equation}\label{eq:padding}
 e^{|D|\pf+o(M)}
 \left(\frac{m!}{M!}\right)^T z^{T(M-m)}\cR_{m,V,K}(z).
\end{equation}

\subsubsection*{The two contributions}

Pass to a subsequence with \(m/M\to\lambda\in[0,1]\).
If \(\lambda=0\), use
\(\cR_{m,V,K}(z)\le(M/m)^{Tm}\cZ_m(m e^y)\le e^{o(M)}\).
The first entry of \eqref{eq:var} bounds the resulting rate.
If \(\lambda>0\), the uniform upper estimate after
\eqref{eq:restricted} applies. In \eqref{eq:padding} we still have \(z=M e^y\).
Rewriting it as \(m\exp(y-\log(m/M))\) and taking the logarithm
of \eqref{eq:padding} divided by \(TM\) gives the upper bound
\[
 (1-\lambda)(1+y+\pf)+\lambda\log\lambda+
                 \lambda L_{V,K}(y-\log\lambda)+o(1).
\]
The replacement of \(m/M\) by \(\lambda\) here is uniform in
the cutoffs, since the slopes are bounded by one and the
pressures are locally bounded by the unrestricted estimate.
For every table,
\[
 \lambda\log\lambda+\lambda l(v;y-\log\lambda)
 =\lambda l(v;y)+\lambda\frac{s(v)}T\log\lambda
 \le \lambda L_{V,K}(y).
\]
Thus the mixed contribution cannot exceed the larger entry of
\eqref{eq:var}. This proves the upper bound.
\end{proof}

The formula is an equality of limiting pressures. It does not
give a rate at which finite cutoffs approximate the supremum.

\section{Why the density cannot stay constant}\label{sec:density}

A pressure limit alone leaves open whether a prescribed density
can persist over a whole interval of rewards. Here we work at
finite \(M\). Let \(R_{\rm e}\) be the sum of spins at the
even-column sites. We prove the following stronger estimate.

\begin{proposition}\label{prop:variance}
Fix \(n\), a compact set of offsets and finite Ising parameters,
and \(\delta>0\). There is \(\kappa>0\) such that for all large
\(M\) with \(\rho_M(\log M+y)\le1-\delta\),
\begin{equation}\label{eq:covlb}
 S^{-1}\Var(u B_H+wR_{\rm e})\ge\kappa(u^2+w^2),\qquad u,w\in\R .
\end{equation}
\end{proposition}

\subsection{Two reversible changes of the marks}

First use the law in \eqref{eq:marked} at \(z=M e^y\). A
horizontal path pairs an ordered list of lower endpoints with
an equally long list of upper endpoints. On each side the marks
divide the corresponding \(U\)-orbits into these lists, except
for orbits with no cut. Here a path type specifies only its
length and starting lower base coordinate. Use the lower
coordinate also to label an upper list, by subtracting one
vertical base step. Two paths of the same type can exchange
their entire upper lists while retaining all their internal
marks. The spins stay at their vertices.

Fix lengths \(a,b\ge1\) and a starting base coordinate. Let
\(C\) be the type of length \(a+b\) there, and \(I,J\)
the types of the first and second pieces of lengths \(a,b\).
Use \(N_C,N_I,N_J\) for the counts. We describe two moves,
including the data that specify their inverses. All exchanges
in a move act on vertical matchings only.

\paragraph{Exchange one piece.}
Choose a path of type \(C\), remove the mark between the two
pieces, and exchange the upper list of the first piece with
that of an existing \(I\). There are \(N_C N_I\) choices.
For the reverse choose a \(J\). Its immediate predecessor on
the lower side and its immediate predecessor on the upper side
must both have type \(I\). Require these predecessor paths to
be distinct from one another and from the chosen \(J\).
Exchange their upper lists. The two pieces now line up on
both sides and can be joined by a mark. There are at most
\(N_J\) reverse choices.

\paragraph{Exchange both pieces.}
Split a \(C\) and exchange the upper lists of both pieces with
those of two distinct existing paths of types \(I,J\),
respectively. For the reverse, independently choose an adjacent
ordered pair \(I,J\) on each side. Require all four paths to
be distinct. Exchange the two upper lists of type \(I\) and
then those of type \(J\), and join the pair on the chosen
lower side. If \(D_-,D_+\) count the adjacent ordered pairs
of distinct paths on the two sides, there are
\(D_-D_++O(M)\) reverse choices. Each path belongs to at most
two adjacent pairs per side.

These operations remain inverse bijections on configurations
with choices when the types \(I,J\) agree. The positions in
the ordered pair distinguish their roles. No marked step
enters a path from the outside, so the only mark removed by
a split is the designated one. Unmarked faces are free to
close or open.

\subsection{A variance inequality}

Let \(j=1,2\) index the moves. For a marked configuration \(X\)
define
\[
 F(X)=M^{-j-1}\sum_{\rm splits} \exp\{E(X')-E(X)\},\qquad
 D(X)=M^{-j}\#\{\text{joins}\}.
\]
Put \(\Delta=e^{-y}F-D\). The dependence on the chosen move is implicit.
The energy change involves only a bounded number of bonds for
fixed \(a,b\). Both normalized functions are bounded. Performing
one move changes \(\Delta\) by at most \(C_0/M\), uniformly on compact
parameter sets. Indeed only a bounded number of paths or their
immediate neighbours change. At most \(O(M^j)\) split choices
are affected, since all other choices use the same spins and
the same vertical edges with the same weights. The number of
affected join choices is \(O(1)\) for the first move and \(O(M)\)
for the second.

The weight ratio in a split is
\((M e^y)^{-1}\exp\{E(X')-E(X)\}\). Reindexing by its inverse
gives, for every test function \(f\),
\[
 \E[\Delta f(X)]
   =\E\left[M^{-j}\sum_{\rm joins}
                   \big(f(X_{\rm joined})-f(X)\big)\right].
\]
Use \(f=1,\Delta,u|\cA|+wR_{\rm e}\), in that order. A join adds
one mark and does not change the spins. Hence
\[
 \E \Delta=0,\qquad \E \Delta^2\le C_0\E D/M,\qquad
 \E[\Delta(u|\cA|+wR_{\rm e})]=u\E D .
\]
Cauchy--Schwarz gives
\begin{equation}\label{eq:markedvar}
     \Var(u|\cA|+wR_{\rm e})\ge M u^2\E D/C_0 .
\end{equation}

\subsection{A move with positive frequency}

\begin{lemma}\label{lem:available}
If \(\E|\cA|/S\le1-\delta\), some move from a finite list
of lengths, locations and exchange rules has \(\E D\) bounded
below by a positive constant. The list and bound work uniformly
for large \(M\) on compact parameter sets.
\end{lemma}
\begin{proof}
We first show that the number of cut orbits of \(U\) is
\(o(M)\) in probability.
On the lower side let \(k\) count orbits with at least one
unmarked step and \(l\) the fully marked orbits. Given \(U\)
and the marks, \(Q\) is determined by one image per path and
per fully marked orbit. Thus it has at most
\(M^{S-|\cA|+l}\) choices. Including the mark weight, spins,
normalization for \(Q\) and number of possible mark sets gives
an upper bound \(e^{O(M)}M^l\) for any fixed choice of \(k,l\)
given \(U\). For independent uniform horizontal matchings,
\[
 \E_{\rm u} M^{k+l}=\binom{2M-1}{M}^{\,n}.
\]
Indeed each row has the cycles of an independent uniform
one-turn permutation. Its cycle generating polynomial is
\(x(x+1)\cdots(x+M-1)/M!\), by inserting one letter at a time.
Since \(\cZ_M(M e^y)\ge e^{-O(M)}\), the probability of
\(k\ge\eps M\) is at most \(\exp(-\eps M\log M+O(M))\).
For the upper side use the image mark set \(Q\cA\) and count
\(Q^{-1}\) in the same fashion.

Suppose the assertion failed. Along a subsequence we could
have \(\E D\to0\) and hence \(\E F\to0\) for every fixed move.
The count of paths \(S-|\cA|\) is at least \(\delta S/2\)
with probability at least \(\delta/2\). Using Markov's inequality
and diagonal selection, choose configurations with this many
paths on which \(D,F\to0\) for every fixed move and with
\(o(M)\) cut orbits on both sides. Pass to a further subsequence
with limiting counts divided by \(M\) for each fixed type and
adjacency. Paths of length greater than \(L\) number at most
\(TM/L\), so at least one type has positive limiting frequency.

If two lengths have positive frequency at the same start,
split the longer one with the shorter as its first piece.
For the first move, \(N_C N_I/M^2\) is then bounded away from
zero. Each split changes only a bounded number of bonds, so its
weight is uniformly bounded below by a positive constant. This
contradicts \(F\to0\).
Thus at a given start there is at most one length of positive
frequency. Choose such a type \(J\). On each side the number
of paths ending immediately before this start is the total
number starting there. By the length tail bound some fixed
preceding type \(I\) has positive frequency. The number of
such paths is identical on both sides. All but \(o(M)\) of
them on each side are followed by a \(J\), by uniqueness of
the length of positive frequency and the same tail bound.
A path can follow itself only on an orbit with a single cut,
and these orbits number \(o(M)\). Both \(D_-/M\) and \(D_+/M\)
are therefore bounded away from zero. The second move has
\(D=(D_-D_++O(M))/M^2\). The \(O(M)\) exclusions for overlapping
pairs cannot cancel the order-\(M^2\) count, contradicting
\(D\to0\).
\end{proof}

\subsection{Removing the marks}

\begin{proof}[Proof of Proposition~\ref{prop:variance}]
For \(q=\log M+y\), use the marked law with
\(z=e^q-1=M\exp(y')\), where \(y'=\log(e^y-1/M)\) stays
in a common compact interval. Given the wiring and the spins,
the number of marks is binomial with parameters \(B_H\) and
\(x=1-e^{-q}\). Thus \(\E|\cA|/S\le1-\delta\) and
\[
 \Var((u/x)|\cA|+wR_{\rm e})
 =\Var(uB_H+wR_{\rm e})+u^2(1-x)\E B_H/x .
\]
The last term is \(O(u^2 S/M)\). By \eqref{eq:markedvar} and
Lemma~\ref{lem:available} the desired variance is at least
\(c_1 S u^2\) for some \(c_1>0\), since \(T\) is fixed.
Condition on the cover and all spins except those at even rows
and even columns. The remaining \(S/4\) spins are independent
with variances uniformly bounded below, giving a second lower
bound \(c_2 S w^2\). Average the two bounds.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{thm:window}]
Suppose the limiting pressure were affine with slope \(d<1\)
on a nontrivial interval. At two distinct interior points the
finite-volume derivatives would converge to \(d\), by convexity
and the pressure limit. Between these points monotonicity would
allow \eqref{eq:covlb} with \(\delta=(1-d)/2\) for large \(M\).
Since \(P_{M,yy}=\Var(B_H)/S\), the difference of derivatives
would be bounded below by a positive constant times the distance,
a contradiction.

The finite optimizer of \(P_M(y,\theta)-dy\) is the unique
offset with expected density \(d\). On compact subintervals
of \(0<d<1\), \eqref{eq:tails} bounds these offsets in a common
compact interval. Every accumulation point minimizes the limiting
objective, and there cannot be two such minimizers by the preceding
argument. Integrating \eqref{eq:covlb} between the finite
optimizers gives a common Lipschitz bound for the inverse, which
passes to the limit.
\end{proof}

\section{The field at a decision tie}\label{sec:decisions}

Increasing the closure reward changes the probability of a
positive spin through a covariance of unknown sign. Holding
the reward fixed and increasing the common even-column field
gives a strictly positive derivative, a variance. Write \(v_M(\theta)\) for
\(\qb-\log M\), \(v(\theta)=v(1/2,\theta)\) for its limit, and put
\begin{equation}\label{eq:tiecurve}
 h_M(y)=\argmin_\theta P_M(y,\theta),\qquad
 h(y)=\argmin_\theta P(y,\theta),\qquad K(y)=P(y,h(y)).
\end{equation}
Here \(h(y)\) is a scalar even-column field, with the other
parameters fixed. The equality \(p_M(\log M+y)=1/2\) for a
given \(\theta\) means exactly \(h_M(y)=\theta\).

\begin{lemma}\label{lem:curve}
The two minimizers in \eqref{eq:tiecurve} are unique.
On compact intervals \(h_M\to h\) and \(v_M\to v\) uniformly,
with continuous limits. For \(y_1<y_2\), \(d_i\in\partial K(y_i)\),
\begin{equation}\label{eq:variation}
 c|h(y_2)-h(y_1)|^2\le (d_2-d_1)(y_2-y_1),\qquad
 c=\tfrac14\sech^2(8J_0+1).
\end{equation}
In particular \(h\) is locally absolutely continuous and
\(\int_{\R}|h'|^2\le1/c\).
\end{lemma}
\begin{proof}
The minimizers lie in \([-4J_0,4J_0]\). Indeed for larger
absolute field the conditional spin mean has the sign of the
field, with absolute value at least \(\tanh(|\theta|-4J_0)\).
This bound integrates to a strict comparison also in the limit.
On the strip \(|\theta|\le4J_0+1\), the function
\(P_M(y,\theta)-c\theta^2/2\) is jointly convex. The Hessian in
direction \((u,w)\) before subtraction is
\(S^{-1}\Var(uB_H+wR_{\rm e})\), bounded below by \(cw^2\)
by conditioning on all but the independent quarter of sites
used in Proposition~\ref{prop:variance}. This argument requires
no density restriction. It passes to the limit.

Strong convexity gives uniqueness, and a uniform pressure error
\(\eps\) on the strip over a compact \(y\)-interval gives an
error at most \(2\sqrt{\eps/c}\) in \(h_M\). The analogous
compactness argument for \(v_M\) uses \eqref{eq:tails}
and uniqueness from Theorem~\ref{thm:window}. Continuity and
uniform convergence follow by taking convergent parameter
subsequences in the common compact boxes.

Partial minimization makes \(K\) convex, with slopes in
\([0,1]\). A supporting line of slope \(d_i\) for \(K\) gives
a supporting plane of slope \((d_i,0)\) for \(P\) at
\((y_i,h(y_i))\). Joint convexity after subtraction of
\(c\theta^2/2\) adds \(c|h(y_2)-h(y_1)|^2/2\) to the support
inequality in each direction. Adding proves \eqref{eq:variation}.
For any disjoint intervals the sum of absolute increments of
\(h\) is therefore at most the square root of their total
length divided by \(\sqrt c\). This proves absolute continuity
on bounded intervals. Summing \eqref{eq:variation} divided by
interval length over a uniform partition and applying Fatou's
lemma to the squared difference quotients proves the integral
bound.
\end{proof}

\subsection{The field making the two thresholds coincide}

At a fixed finite \(M\ge2\), set
\[
 G_M(\theta)=\min_y\{P_M(y,\theta)-y/2\}.
\]
Differentiating the stationarity equation, using \(\Var(B_H)>0\),
gives
\begin{align}
 G'_M(\theta)&=p_M(\qb)-1/2,\nonumber\\
 G''_M(\theta)&=\frac1S\min_a\Var(R_{\rm e}-aB_H)
 \ \ge\ \tfrac14\sech^2(|\theta|+4J_0).
 \label{eq:schur}
\end{align}
The variance is evaluated at \(y=v_M(\theta)\).
The right side follows by the same conditioning as before.
Since \(G'_M\) has opposite signs outside the field interval
\([-4J_0,4J_0]\), there is precisely one common field \(\theta_M^*\) at which
the decision ties at the half-density point. This statement
concerns varying \(\theta\) along the half-density constraint.

The pair \((v_M(\theta_M^*),\theta_M^*)\) converges to the
unique joint minimizer of \(P(y,\theta)-y/2\). In fact the
field and offset can be restricted to a common compact rectangle.
Strong convexity in the field in the joint sense forces all
minimizers to have the same field. The offset is then unique
by Theorem~\ref{thm:window}. At a nondifferentiable point,
separate minimization in the two coordinates need not imply
joint minimization.

\subsection{First and last ties}

The argument below only needs a compact interval \(J=[l,r]\)
of offsets and an open interval \(I\) of fields for which,
for all large \(M\), every nonnegative-reward tie is in \(J\)
in offset coordinates and \(h(l)>\theta>h(r)\) for \(\theta\in I\).
For \eqref{eq:parameters} the last paragraph of the proof
of Theorem~\ref{thm:scale} gives such intervals containing
\(\theta_0\) in the field range, shrinking it slightly to
retain strict inequalities in the limit.

\begin{proof}[Proof of the fixed-coupling assertion of Theorem~\ref{thm:offset}]
For \(\theta\in I\), the finite and limiting sets of tie offsets are
\[
 \mathcal Y_M(\theta)=\{y\in J:h_M(y)=\theta\},\qquad
 \mathcal Y(\theta)=\{y\in J:h(y)=\theta\}.
\]
By uniform convergence, any limit of a subsequence of offsets
\(y_M\in\mathcal Y_M(\theta)\) belongs to \(\mathcal Y(\theta)\).
Conversely, each point of
\(\mathcal Y(\theta)\) where both signs of \(h-\theta\) occur in every
neighbourhood is approximated along the full sequence. Indeed,
choose a point of each sign in the neighbourhood and use the
intermediate value theorem for \(h_M\).

Local extrema, including non-strict extrema, have at most
countably many distinct values. Each is the extremal value
on some closed interval with rational endpoints. Outside
these values every point of \(\mathcal Y(\theta)\) satisfies the
two-sign condition. Compactness then gives Hausdorff convergence,
by covering \(\mathcal Y(\theta)\) with finitely many small neighbourhoods.
In particular the least and greatest ties converge in offset
coordinates. Subtracting \(v_M(\theta)\) proves the claim.
\end{proof}

For almost every field in \(I\) the limiting tie set is finite.
In fact
\[
             \int_I \# \mathcal Y(\theta)\,d\theta\le\sqrt{|J|/c}.
\]
Count the intervals in a dyadic partition of \(J\) whose endpoint
values strictly straddle \(\theta\). Integrating gives at most
the sum of absolute increments, bounded by Lemma~\ref{lem:curve}.
Apart from the countable exceptional values and the values at
the partition points, any finite set of distinct ties forces
at least that many straddles at sufficiently fine resolution.
Take a lower limit and apply Fatou's lemma.

\begin{proposition}[Tests at a specified field]\label{prop:first}
Define
\[
 a=\min\{y\in J:h(y)\le\theta\},\qquad
 b=\inf\{y\in J:h(y)<\theta\},\qquad v=v(\theta).
\]
Without excluding any \(\theta\in I\), the first gap
\(\Delta_M=\qd-\qb\) satisfies
\begin{equation}\label{eq:first}
 a-v\le\liminf_M\Delta_M\le\limsup_M\Delta_M\le b-v .
\end{equation}
For any choice of decision ties \(q_{\rm tie}\) in the window,
\begin{equation}\label{eq:separate}
 \liminf_M |q_{\rm tie}-\qb|
 \ \ge\ 2\{P(v,\theta)-K(v)\}
 \ \ge\ c|\theta-h(v)|^2 .
\end{equation}
\end{proposition}
\begin{proof}
Before \(a\) each compact initial interval has a uniform strict
margin. Each point with \(h<\theta\) bounds the first tie from
above for all sufficiently large \(M\). This proves
\eqref{eq:first}. For any limiting tie \(y\), the functions
\(P(\cdot,\theta)-(\cdot)/2\) and \(K(\cdot)-(\cdot)/2\)
agree there. The first has its minimum at \(v\) and the
second is \(1/2\)-Lipschitz. Comparing their values at \(v,y\)
gives the first inequality in \eqref{eq:separate}. Strong
convexity in the field gives the second.
\end{proof}

For convergence of the first tie alone it suffices that \(a=b\).
A later return to the tie field is harmless. This distinction
will matter when interpreting the numerical experiment.

\section{Which threshold comes first?}\label{sec:weak}

At weak coupling there is a direct answer in terms of the
position of the applied field between two tie fields. We first
identify the local contribution whose count changes when the
wiring changes.

\subsection{A square one edge from a tie}

Write \(t_e=t\alpha_e\), \(|\alpha_e|\le1\), and \(z_i=\tanh h_i\)
in this section. On a simple bipartite graph of maximum degree
four, let \(m_i\) be the mean of the BP belief and \(M_i\) the
true mean. For \(3t<1\), \eqref{eq:bp} is a contraction in the
maximum norm, since each input derivative is bounded by \(t\)
in absolute value.

\begin{lemma}\label{lem:five}
If \(m_o=O(t^5)\), then
\begin{equation}\label{eq:five}
 M_o-m_o=-2t^5\sum_{a\sim o}
  \sum_{\substack{C\ni a,\ o\notin C\\ C\text{ a four-cycle}}}
 \alpha_{oa}\left(\prod_{e\in C}\alpha_e\right)
 z_a\prod_{i\in V(C)}(1-z_i^2)+O(t^6).
\end{equation}
Each square is counted without orientation. The remainder is
uniform in graph size for a uniform bound on \(|m_o|/t^5\).
\end{lemma}
\begin{proof}
The local expansion is the five-edge term also used
in~\cite{errors}. We give the details to justify uniformity
over covers. First restrict to the induced ball of radius five.
BP changes at the root by \(O(t^6)\), since the lost incoming
fields at distance five are \(O(t)\) and five updates towards
the root gain five factors of \(t\). Equivalently one can
unfold the fixed-point equations to depth five.

For the true marginal, condition on all exterior spins and
compare with the free ball. Couple single-site heat baths on
the ball by updating the same random site with a common uniform
number. A stationary coupling exists on the finite state space
and has the two Gibbs laws as its marginals. A changed neighbour
changes the conditional positive probability by at most \(t\),
by the formula for the conditional mean. Removing an exterior
interaction also costs at most \(t\). The stationary disagreement
probabilities \(d_i\) therefore satisfy
\[
 d_i\le t\sum_{j\sim i,\ j\ {\rm inside}}d_j+
                 4t\,\mathbf1_{\{\operatorname{dist}(i,o)=5\}}.
\]
Iterating for \(4t<1\), the first nonzero boundary term at the
root has order \(t^6\). This bound is uniform in the exterior
condition. It suffices to calculate on the bounded ball.

Let \(b_i,b_{ij}\) be the fixed-point beliefs on the ball and
\(\chi_i=\sigma_i-m_i\). BP consistency gives the factorization
of the Gibbs density up to normalization
\[
    \prod_i b_i(\sigma_i)
    \prod_{ij\in E}\frac{b_{ij}(\sigma_i,\sigma_j)}
                          {b_i(\sigma_i)b_j(\sigma_j)}
   =\prod_i b_i(\sigma_i)\prod_{ij\in E}(1+k_{ij}\chi_i\chi_j).
\]
Proportionality to the Gibbs weight follows by cancelling
the incoming message factors. The binary pair ratio has the
displayed form because its two marginals are fixed. For cavity
means \(u,v\) on the edge, the pair probabilities are proportional
to \((1+u\sigma_i)(1+v\sigma_j)(1+t_e\sigma_i\sigma_j)\), so
\[
           k_{ij}=\frac{t_e(1+t_e uv)^2}
                         {(1-t_e^2u^2)(1-t_e^2v^2)}
                  =t\alpha_e+O(t^2).
\]
All estimates are uniform for \(|u|,|v|\le1\).

Expand the second product under the independent beliefs.
The denominator is \(1+O(t^4)\), since a degree-one vertex
kills a term. For the numerator of \(M_o-m_o\) insert
\(\chi_o\). At the root a support of even degree now has
an odd centred moment, of order \(O(t^5)\), and the term
with root degree zero vanishes. All other vertices in the
support must have degree at least two. Up to five edges the
only surviving shape at leading order is a square avoiding
the root with a single edge from the root to that square.
Indeed a simple bipartite support with two cycles has at
least six edges, and a unicyclic support with one leaf must
use one edge outside the cycle at this order.

At \(a\) the third centred moment is
\(-2m_a(1-m_a^2)\), the other square moments are \(1-m_i^2\),
and the root contributes \(1-m_o^2\). Since \(m_i=z_i+O(t)\)
this proves \eqref{eq:five}. All contributing supports are
inside the ball.
\end{proof}

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=1.19cm,y=1.02cm,font=\small]
\begin{scope}
 \node[ink] at (1,1.84) {One sheet};
 \fill[sea!9] (1,0) rectangle (2,1);
 \draw[edge] (0,1)--(0,0)--(1,0);
 \draw[accent] (1,0) rectangle (2,1);
 \draw[rust,line width=1.5pt] (0,1)--(1,1);
 \foreach \x in {0,1,2} \foreach \y in {0,1}
   \node[nodept] at (\x,\y) {};
 \node[above] at (0,1.04) {\(o\)};
 \node[above] at (1,1.04) {\(a\)};
 \node[sea] at (1.5,.5) {\(C\)};
\end{scope}
\draw[ghost!60] (3,-.25)--(3,1.92);
\begin{scope}[shift={(4,0)}]
 \node[ink] at (2.75,1.84) {Two sheets with one transposition};
 \foreach \x/\s/\i in {0/1/1,5.5/-1/2}{
   \begin{scope}[shift={(\x,0)},xscale=\s]
     \draw[edge] (0,1)--(0,0)--(2,0) (1,0)--(1,1)--(2,1);
     \draw[rust,line width=1.5pt] (0,1)--(1,1);
     \node[above] at (0,1.04) {\(o_{\i}\)};
     \node[above] at (1,1.04) {\(a_{\i}\)};
   \end{scope}}
 \draw[accent] (2,1)--(3.5,0);
 \draw[accent,preaction={draw=white,line width=4pt}] (2,0)--(3.5,1);
 \foreach \x in {0,1,2,3.5,4.5,5.5} \foreach \y in {0,1}
   \node[nodept] at (\x,\y) {};
\end{scope}
\end{tikzpicture}
\caption{The edge \(oa\) and the square \(C\) give a term of order
\(t^5\). Reflect the drawing of the second sheet and exchange the
two rightmost vertical matches. The crossing is not a vertex.
Neither lift of \(C\) now closes in four steps, and the BP beliefs
are unchanged.}\label{fig:ladder}
\end{figure}

\begin{corollary}[Six sites]\label{cor:six}
On the free \(2\times3\) grid let \(o\) be the top left corner and
\(a\) the middle site of the top row. Lift all edges by the identity
except the rightmost vertical edge, lifted by a permutation
\(\varphi\) of \(M\) sheets. At the base BP tie field at \(o\),
\[
 \frac1M\sum_{s=1}^M M_{o,s}
   =\frac{\Fix(\varphi)}M\,t^5 K_o+O(t^6),\qquad
 K_o=-2\alpha_{oa}\left(\prod_{e\in C}\alpha_e\right)
             z_a\prod_{i\in V(C)}(1-z_i^2),
\]
where \(C\) is the right square. This holds uniformly in the
permutation and the number of sheets.
\end{corollary}
\begin{proof}
BP lifts at every step and at its unique weak-coupling fixed
point. The tie field exists uniquely for small \(t\), since
the incoming fields are \(O(t)\) with derivatives \(O(t)\)
in that field by contraction. Every lifted four-cycle projects
to a non-backtracking four-step circuit. The left square always
passes through the corresponding root. The right square reached
from \(a\) closes precisely at fixed points of \(\varphi\).
Apply Lemma~\ref{lem:five}.
\end{proof}

\subsection{From a count to a decision}

Return to the signs of \eqref{eq:parameters} and put
\(|t_e|=t\), \(r=\tanh h_{\rm odd}\in(0,1)\) fixed.
Let \(m_{\rm B}\) be the common even-column BP mean.
On a cover write \(\bar m_H=2\bar p_H-1\).

\begin{proposition}\label{prop:weak}
Set \(A=8r(1-r^2)^2\). For small \(t\) the two even-column
tie fields on the base satisfy
\begin{equation}\label{eq:split}
       \theta_{\rm B}-\theta_1=A t^5+O(t^6).
\end{equation}
At the interpolated field of Theorem~\ref{thm:offset},
\begin{equation}\label{eq:linear}
       2p_M(q)-1=A t^5\{\rho_M(q)-\alpha+O(t)\},
\end{equation}
uniformly in \(q,n,M\).
\end{proposition}
\begin{proof}
If \(|\theta|>4\atanh t\), the even-column means, true and
BP, have the sign of the field. This follows by conditioning
in the first case and bounding each incoming field in the second.
In the remaining range \(\partial_\theta m_{\rm B}=1+O(t)\).
Indeed differentiating \eqref{eq:bp} gives a maximum message
derivative at most \(t/(1-3t)\). The true base mean is strictly
increasing because it is proportional to the derivative of
\(\log Z\) with respect to the common field and its derivative
is a positive multiple of the spin-sum variance. Thus both ties
exist uniquely.

For \(\theta=\theta_{\rm B}-c t^5\) with \(c\) bounded,
\(m_{\rm B}=-c t^5+O(t^6)\). Every four-cycle of a lift projects
to a unit square since \(n\ge8\). In \eqref{eq:five} an
even-column attachment has \(z_a=O(t)\). At an odd-column
attachment the tail is horizontal and positive, and the square
has negative sign product. The contribution is
\(2r(1-r^2)^2t^5+O(t^6)\). Each closed square has two odd-column
sites, each admitting exactly one outward horizontal tail.
Dividing \(2B_H\) by the number \(S/2\) of even-column sites
gives
\begin{equation}\label{eq:individual}
              \bar m_H=m_{\rm B}+A t^5 B_H/S+O(t^6).
\end{equation}
On one sheet \(B_H=S\). The choices \(c=0,2A\) bracket the
true tie and \eqref{eq:split} follows by substitution.
Averaging \eqref{eq:individual} under the wiring law at the
interpolated field proves \eqref{eq:linear}.
\end{proof}

\subsection{An estimate uniform in the two limits}

\begin{proof}[Proof of the weak-coupling assertion of Theorem~\ref{thm:offset}]
At zero coupling let the spins be independent with the prescribed
fields, and write \(V=\sum_{ij}J_{ij}\sigma_i\sigma_j\).
Changing a single spin changes \(V\) by at most \(8\atanh t\).
Exposing the spins one at a time gives centred martingale
increments of conditional range at most this quantity. By
Taylor's formula each conditional exponential moment is at most
\(1+O(t^2)\). Jensen's inequality and iteration give
\[
             0\le\log\E e^V-\E V\le C S t^2 .
\]
Both the uncoupled partition function and \(\E V\) are
independent of the matching choices. Up to a term independent
of \(y\), Lemma~\ref{lem:spinless} therefore gives
\(P_M=f(y)+O(t^2+\eta_M)\) on compact intervals. The derivative
\(f'(y)=\min(e^y,1)\) is 1-Lipschitz. Left and right secants
of length \(\sqrt{t^2+\eta_M}\) show that
\[
        \rho_M(\log M+y)=\min(e^y,1)+O(t+\sqrt{\eta_M}).
\]
Take two fixed negative offsets where \(e^y\) strictly brackets
both \(1/2\) and the allowed compact set of \(\alpha\)'s.
Monotonicity of \(\rho_M\) and \eqref{eq:linear} confine all
ties to this interval, and the opposite signs ensure existence.
Inverting the exponential there gives
\[
 \qb=\log M-\log 2+O(t+\sqrt{\eta_M}),\qquad
 q_{\rm tie}=\log M+\log\alpha+O(t+\sqrt{\eta_M}).
\]
This proves \eqref{eq:offset}.
\end{proof}

Fix a closed interval inside \((0,1/2)\) or \((1/2,1)\). For
\(\alpha\) in this interval and sufficiently small fixed \(t>0\),
all ties precede the half-density point in the first case and
follow it in the second, with a gap bounded away from zero as
\(M\to\infty\). For fixed \(n,t\) the endpoint signs persist on
a slightly larger interval. Applying the level-set argument of
Section~\ref{sec:decisions} to the affine change of field gives
limits \(\log(2\alpha)+O(t)\) for the first and last gaps outside
a countable set of \(\alpha\)'s.

For example, \(\alpha=1/4\) and \(3/4\) give limiting gaps
\(-\log 2\) and \(\log(3/2)\) at weak coupling. The field interval
has width of order \(t^5\), so this comparison requires tuning
the field as \(t\) decreases.

\section{The gap at the original parameters}\label{sec:num}

For \eqref{eq:parameters} the even-column probability is below
\(0.49\) on one side of the window and above \(0.508\) on the other. At \(n=8\)
we estimate a tie near closure density \(0.35\). Does the
\emph{first} tie precede half closure by a limiting positive amount?

\begin{conjecture}\label{conj:gap}
At \(n=8\) and the parameters in \eqref{eq:parameters},
\(\lim_{M\to\infty}(\qd-\qb)\) exists and is strictly negative.
\end{conjecture}

\subsection{What was measured}

We sampled the joint law \eqref{eq:joint} and recorded the fraction
of closed squares and the fraction of positive spins in even columns.
At each size we used seven offsets
\[
             y=-1.24,\ -1.14,\ -1.04,\ -0.94,\ -0.84,\ -0.69,\ -0.63 .
\]
We estimated \(y_{\rm f}=\qb-\log M\) by linear interpolation of
the last two density observations. To estimate a local decision
tie, we fitted a line by ordinary least squares to the first five
probability observations and took its crossing of \(1/2\). Each
observation is an equally weighted mean of four runs.
Figure~\ref{fig:offsets} shows the largest cover and
Table~\ref{tab:gap} reports the results at all five sizes.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]

\begin{scope}[shift={(0,0)}]
\node[ink] at (2.8,3.46) {Closure density};
\draw[ghost] (0,3)--(0,0)--(5.65,0);
\foreach \x/\tick in {.328/-1.24,1.968/-1.04,3.608/-0.84,5.248/-0.64}
  \draw[ghost] (\x,0)--++(0,-.06) node[below,ink] {\(\tick\)};
\foreach \y/\tick in {.6/0.30,1.6/0.40,2.6/0.50}
  \draw[ghost] (0,\y)--++(-.06,0) node[left,ink] {\(\tick\)};
\node[ink] at (2.8,-.79) {\(y=q-\log M\)};
\draw[ghost,dashed] (0,2.6)--(5.65,2.6);
\draw[rust,densely dotted,thick] (5.05423,2.60000)--++(0,-2.6);
\draw[accent] (4.83800,2.46461)--(5.33000,2.77266);
\fill[ink] (0.32800,0.39644) circle (1.65pt);
\fill[ink] (1.14800,0.69093) circle (1.65pt);
\fill[ink] (1.96800,1.02019) circle (1.65pt);
\fill[ink] (2.78800,1.38086) circle (1.65pt);
\fill[ink] (3.60800,1.78155) circle (1.65pt);
\fill[ink] (4.83800,2.46461) circle (1.65pt);
\fill[ink] (5.33000,2.77266) circle (1.65pt);
\node[left,rust,fill=white,inner sep=1.5pt] at (5,1) {\(-0.664\)};
\end{scope}

\begin{scope}[shift={(7.8,0)}]
\node[ink] at (2.8,3.46) {Even-column probability};
\draw[ghost] (0,3)--(0,0)--(5.65,0);
\foreach \x/\tick in {.328/-1.24,1.968/-1.04,3.608/-0.84,5.248/-0.64}
  \draw[ghost] (\x,0)--++(0,-.06) node[below,ink] {\(\tick\)};
\foreach \y/\tick in {.3/0.497,1.2/0.500,2.1/0.503,3/0.506}
  \draw[ghost] (0,\y)--++(-.06,0) node[left,ink] {\(\tick\)};
\node[ink] at (2.8,-.79) {\(y=q-\log M\)};
\draw[ghost,dashed] (0,1.2)--(5.65,1.2);
\draw[rust,densely dotted,thick] (2.21894,1.20000)--++(0,-1.2);
\draw[accent] (0.32800,0.41914)--(3.60800,1.77361);
\fill[ink] (0.32800,0.51869) circle (1.65pt);
\fill[ink] (1.14800,0.78851) circle (1.65pt);
\fill[ink] (1.96800,0.86628) circle (1.65pt);
\fill[ink] (2.78800,1.40477) circle (1.65pt);
\fill[ink] (3.60800,1.90363) circle (1.65pt);
\fill[ink] (4.83800,2.58828) circle (1.65pt);
\fill[ink] (5.33000,2.92570) circle (1.65pt);
\node[right,rust,fill=white,inner sep=1.5pt] at (2.38,.55) {\(-1.009\)};
\end{scope}
\end{tikzpicture}
\caption{Two level crossings at \(n=8,\ M=256\). Each dot is the
mean of four runs. The solid segments show the two-point
interpolation for the closure density and the five-point fit
for the spin probability. Dotted verticals mark their crossings
of \(1/2\). The vertical scales differ.}\label{fig:offsets}
\end{figure}

\begin{table}[tbp]
\centering
\small
\begin{tabular}{rrrrrrr}
\toprule
 \(n\)&\(M\)&\(\widehat y_{\rm f}\)&\(\widehat y_{\rm tie}\)&
 Gap&Closure at tie&Gap by interpolation\\
\midrule
8&32 &\(-0.663\)&\(-0.981\)&\(-0.318\)&0.363&\(-0.293\)\\
8&64 &\(-0.663\)&\(-1.001\)&\(-0.338\)&0.356&\(-0.324\)\\
8&128&\(-0.663\)&\(-1.021\)&\(-0.357\)&0.349&\(-0.349\)\\
8&256&\(-0.664\)&\(-1.009\)&\(-0.346\)&0.353&\(-0.314\)\\
12&32&\(-0.663\)&\(-0.988\)&\(-0.325\)&0.361&\(-0.323\)\\
\bottomrule
\end{tabular}
\caption{Estimated offsets and their difference
\(\widehat y_{\rm tie}-\widehat y_{\rm f}\), rounded separately.
The last column replaces the five-point fit by interpolation
between the two adjacent probabilities straddling \(1/2\).
The closure at the fitted tie is interpolated between adjacent
density observations.}\label{tab:gap}
\end{table}

At \(n=8,\ M=256\), the interpolated probability at the density
midpoint was \(0.5051\). Fitting separately to each of the four
runs per offset gave gaps from \(-0.383\) to \(-0.311\). Grouping
by the two starting procedures described below gave \(-0.357\)
and \(-0.333\). These ranges describe sensitivity to the runs
and are not confidence intervals.

\subsection{Sampling the wiring and the spins}

A sweep visits the base vertices in row order, from left to
right within each row. It makes \(M\) proposals on the east
matching and then \(M\) on the north matching at each vertex.
It finishes with one heat-bath update at each lifted site in
the same order, with sheets consecutive. Given its neighbours,
the odds of a positive spin at \(i\) are
\[
       3^{\sum_{j\sim i}\sgn(J_{ij})\sigma_j}
       \begin{cases}3/7&i\text{ in an even column},\\
                     9&i\text{ in an odd column}.\end{cases}
\]

For a wiring proposal on a matching, choose one of the two
incident faces uniformly as the first face. Choose a length \(L\)
by starting at one and extending with probability \(1/2\) until
stopping or reaching seven. Select an input \(i\) uniformly.
With probability \(1/2\) choose a second input \(j\) uniformly.
Otherwise follow the other three sides of the first face from
\(i\) to the target fibre and take \(j\) to be the current
preimage of that target. An exchange then closes the first
face at \(i\). Equal inputs give a null move.

Exchange the two images on this matching and on the next
\(L-1\) parallel matchings, moving away from the first face
and transporting the two inputs along the transverse edges.
In the interior of this strip the face permutations are
unchanged up to conjugacy. Only the two ends contribute
to \(\Delta B_H\), with \(|\Delta B_H|\le4\).
For fixed first input, direction and length the reverse move
uses the same pair of inputs. If \(I\) indicates closure of
the first face at \(i\), the forward probability of choosing
this second input is \((1+M I_{\rm after})/(2M)\).
The Metropolis--Hastings acceptance probability is therefore
\[
       \min\left\{1,\exp(\Delta E_H+q\Delta B_H)
               \frac{1+M I_{\rm before}}{1+M I_{\rm after}}\right\}.
\]
Each update preserves the joint law. At \(L=1\) every
transposition is possible.

\paragraph{Run lengths and initialization.}
Two runs used independent uniform matchings and fair spins.
Two started at the identity with all spins positive and ran
200 preliminary sweeps at \(q=0\). All four discarded 1800
sweeps at the target reward before taking 16 blocks of
\(\max(130,\operatorname{round}(2\,000\,000/S))\) sweeps,
recording both statistics after each sweep. We used the
64-bit Mersenne Twister with seeds \(9419000+1000i+10j+k\).
The zero-based indices \(i,j,k\) enumerate respectively the sizes
\((8,128),(8,256),(8,64),(8,32),(12,32)\), the seven offsets
in increasing order, and the four runs, with the preliminary
sweeps used for odd \(k\).

\paragraph{Sensitivity to initialization.}
At \(n=8,\ M=128,\ y=-0.63\) two pilot runs from the identity
and positive spins without preliminary sweeps gave mean closure
\(0.988\), compared with \(0.517\) in the main runs. We excluded
the pilot data and used fresh seeds. Both main starts could miss
the same long-lived region of nearly flat wirings. The data
cannot rule out this bias or an earlier crossing between samples.

\subsection{What would settle the conjecture}

By Proposition~\ref{prop:first} it suffices to certify \(a=b<v\)
at \(\theta_0\). This would follow if the limiting tie curve
crosses \(\theta_0\) before the density midpoint without touching
it earlier. One approach is to bound \eqref{eq:var} from both sides by finite
tables, with explicit errors for long strips and flat components.
The compactness proof in Section~\ref{sec:pressure} gives no
cutoff at the required precision.

\paragraph{Concluding remark.}
The inference question has a finite answer even while the limit
remains open. On the original torus the fourth BP iterate incurs
less expected Hamming loss than the fixed point. On covers the same
messages allow either sign of the averaged decision. At weak
coupling, \eqref{eq:linear} quantifies what the fraction of closed
squares adds to those messages.

\appendix
\clearpage
\section{Rational tests for the four messages}\label{app:bp}

The following Python 3 code checks the numerical inequalities in
Lemma~\ref{lem:iteration}. The four-dimensional iteration is valid
because the initialization is uniform. Uniqueness in the full
message space was proved separately in Theorem~\ref{thm:convex}.

{\fontsize{9}{10.4}\selectfont
\begin{verbatim}
from fractions import Fraction as F
from math import prod, floor, ceil
c = tuple(F(x,10**15) for x in
          (-112620460992147,205391452469207,-6938101159611,-267788234414526))
I = [(1,2,2),(0,3,3),(1,1,2),(0,0,3)]
def prob(z,i,row):
    a = 4 if i%2 else -2
    r = (5+a)*prod(1+z[j] for j in row)
    return r/(r+(5-a)*prod(1-z[j] for j in row))
def T(z):
    return tuple((-1 if i==3 else 1)*(prob(z,i,row)-F(1,2))
                 for i,row in enumerate(I))
def dist(z):
    return max(abs(x-y) for x,y in zip(z,c))
assert dist(T(c)) < F(1,10**15)
J = [[(1-4*T(c)[i]**2)*I[i].count(j)*(-1 if i==3 else 1)/(2*(1-c[j]**2))
      for j in range(4)] for i in range(4)]
D = J
for _ in range(4):
    D = [[sum(x*y for x,y in zip(r,s)) for s in zip(*J)] for r in D]
assert max(sum(map(abs,r)) for r in D) < F('0.662')
z = l = u = (F(0),)*4
for _ in range(4):
    z = T(z)
assert F('0.52636') < prob(z,0,(1,1,2,2)) < F('0.52638')
assert F('0.56387') < prob(z,1,(0,0,3,3)) < F('0.56390')
k = 10**48
for _ in range(64):
    a,b = T(l),T(u)
    l = tuple(F(floor(k*min(i,j)),k) for i,j in zip(a,b))
    u = tuple(F(ceil(k*max(i,j)),k) for i,j in zip(a,b))
assert max(dist(l),dist(u)) < F('1.61e-8')
for s in [-1,1]:
    z = tuple(x+F(s,10**11) for x in c)
    assert F('0.48959') < prob(z,0,(1,1,2,2)) < F('0.48960')
    assert prob(z,1,(0,0,3,3)) > F('0.655')
\end{verbatim}
}

\section{Checking the local inequality}\label{app:local}

The next two pages give a second, independent Python 3.10 or later
program. Concatenate the two listings in order, or extract the last
two verbatim blocks of the appendix source. No solver or input file
is needed. Only the coefficients on the next page depend on the
linear program. Each row uses one orbit of the two patch reflections
as a reference and subtracts a second orbit with the same translated
and reflected support. The order of the list of sites and the first
occurrence of each class fix the order of the coefficients.
\clearpage
\noindent\textbf{Local certificate, part 1.} The integers \(w_j\) of
\eqref{eq:cert}, read across rows.
{\fontsize{8.6}{10.0}\selectfont
\begin{verbatim}
vals = list(map(int, """
-8498453612 -1405409862 10000000000 1355195581 -10000000000 -1198835983
-10000000000 -10000000000 -5530801870 5804985497 10000000000 -10000000000
-10000000000 -10000000000 10000000000 -9302724832 -10000000000 -10000000000
-10000000000 2453697493 4273876033 10000000000 -10000000000 10000000000
10000000000 10000000000 -10000000000 9242656828 10000000000 -1564951374
-1744202937 -10000000000 10000000000 4766858024 -7032940516 -269872305 8882604509
10000000000 -578610696 -5616547015 10000000000 -1437864587 -10000000000 -810708300
-2649046535 -3257723739 9779946055 -10000000000 -2287947991 -6036530940 -167082429
-10000000000 -4562400276 -10000000000 7190951800 10000000000 189513590 1470757811
-1854091360 2580192700 5144400696 -637389716 8256171090 10000000000 -5168505230
-10000000000 -1981070792 -4554001735 -8694347395 -10000000000 -10000000000
-1193175652 -11065238 -60097778 -475798472 1861179088 10000000000 1770424607
-8981624450 -10000000000 10000000000 10000000000 8501643006 7941402171
-10000000000 -2466670102 -5832764181 10000000000 -2767792277 10000000000
10000000000 106309416 -6253091116 -5656904553 2432040798 -2649325275 -10000000000
-4378343140 2394913427 -10000000000 6642145230 -10000000000 5987308170 4828901789
10000000000 -345907953 10000000000 -3967571099 -5871847573 10000000000
-10000000000 -10000000000 10000000000 10000000000 7317892829 -10000000000
1941047860 -9737667200 2033239316 -10000000000 10000000000 3331054784 -10000000000
-7517828524 10000000000 3924952236 -10000000000 9666741480 -1408696543
-10000000000 -10000000000 7903322770 10000000000 -10000000000 10000000000
-7859607847 -616061028 834497456 2048535970 -79540438 23792627 10000000000
4007230602 -10000000000 -1582548993 5068017324 -10000000000 -936527239 4126159775
5181021271 341081745 -1413953560 8782899899 -10000000000 -10000000000 -10000000000
-10000000000 -5478913040 6230337830 -3799827477 -165574396 80728169 -10000000000
5574406706 -9019502481 842787725 -1466321255 -2294979604 -5251190050 1579267644
10000000000 -8155353172 10000000000 -8654028706 4162980157 -4558893660 8282655384
-1356846858 -6134547145 3375617084 4249321780 -78265173 2448380579 4527671850
-638714452 10000000000 10000000000 -6805271185 -1789126369 -2429563784 10000000000
-10000000000 10000000000 7342739637 -1242934963 1187857839 7867496877 10000000000
-10000000000 10000000000 -1426480309 -10000000000 10000000000 2586117458
5907382826 -10000000000 10000000000 10000000000 9913227102 -7420452137 -30685566
-7862039326 1826880433 9968202291 -3820749914 2058702596 10000000000 8196154373
-3416492664 6824433483 10000000000 -6316350261 10000000000 10000000000
-10000000000 -5374200572 -10000000000 61850567 -572934497 -6831619254 2178470627
-10000000000 10000000000 -777726169 10000000000 42934291 -1046490077 -79984276
-2643103216 1992063498 1632515585 356423096 -210947904 126075052 5715684703
-245382549 993492151 -337880677 4419781052 -7452246403 -1997312 1048828361
-10000000000 3938921498 -10000000000 580534644 10000000000 -1363704452 605272332
-5126162334 5997467960 -1243707159 -6469906341 6146082290 -1185729230 -1566756320
2578074663 -10000000000 -10000000000 -838358316 2475487485 6062511477 -889605599
-3707004910 -1598392830 -759812353 10000000000 -8408601083 -9535097266 -4142919708
9843164906 8605639375 7615850050 9905393158 3020238917 -8756008630 9155984232
4071524080 -2617465805 1266120261 2226355708 -4887367454 11835301 -3934742404
2584619491 10000000000 -2219661914 8540981791 498111707 -1916149085 -562630608
3519134521 -2895382300 -4025635448 700377417 -9058826289 8709657042 -6137829444
-1025141416 4180458041 -10000000000 -8655082653 -298591833 3488480366 64395406
10000000000 315345917 648261807 -102117293 -27747532 757918946 177655441 193156616
83916800 -1557160651 1664611647 1853628532 10000000000 -10000000000 -45681578
-768096075 4736975431 -455660696 -870342195 4389812751 627511434 5173001517
164694041 -68829768 -66545289 1594585568 -6272098370 401445551 -79849624 46796651
163241017 287526311 253593939 -2222854430 174697356 -2019028446 -314874726
-698229925 -1137036661 -730995971 -1322799089 277007691 217349920 -13693439
-786287766 910014089 4035121527 353657297 588981786 -486719364 -200302862
6008638213 -838773892 -1683936437 -372524033 -29753365 58016830
""".split()))
\end{verbatim}
}

\clearpage
\noindent\textbf{Local certificate, part 2.} Generate the orbit pairs
and minimize over the rim.
{\fontsize{8.3}{9.65}\selectfont
\begin{verbatim}
from itertools import combinations, product
from math import prod
from fractions import Fraction as F

C = [(0,0), (0,2), (1,1), (-1,1)]
B = [(x,y) for x in range(-3,4) for y in range(-2,5)
     if abs(x)+abs(y-1) == 3]
H = [(x,y) for x in range(-3,4) for y in range(-2,5)
     if abs(x)+abs(y-1) <= 3 and (x+y)%2]
L = C+B+H
def mask(P):
    return sum(1 << L.index(t) for t in P)
def orbit(P):
    return sorted({mask((a*x,1+b*(y-1)) for x,y in P)
                   for a,b in product([-1,1],repeat=2)})
def normal(P,a,b):
    Q = sorted((a*x,b*y) for x,y in P)
    u,v = Q[0]
    return tuple((x-u+u%2, y-v) for x,y in Q)
classes = {}
for k in [1,2,3]:
    for P in combinations(L,k):
        A = orbit(P)
        if A[0] == mask(P):
            key = min(normal(P,a,b) for a,b in product([-1,1],repeat=2))
            classes.setdefault(key,[]).append(A)
pairs = [(rows[0],u) for rows in classes.values() for u in rows[1:]]
assert len(pairs) == len(vals) == 372
assert sum(map(abs,vals)) == 1917633172676
d = 4*10**9
coeff = {1:d//2, 2:d//2}
for (A,B0),u in zip(pairs,vals):
    for row,t in [(A,u),(B0,-u)]:
        for m in row:
            coeff[m] = coeff.get(m,0) + (4//len(row))*t
def sign(m,q):
    return (-1)**((m & ~q).bit_count())
def field(x):
    return 4 if x%2 else -2
def star(x,y,s):
    neighbours = [(i,-1 if a==x and x%2 else 1)
                  for i,(a,b) in enumerate(C+B) if abs(a-x)+abs(b-y)==1]
    def weight(t):
        return (5+t*field(x))*prod(2+t*e*s[i] for i,e in neighbours)
    p,m = weight(1),weight(-1)
    return p+m,p-m
terms = [(m & 65535,m >> 16,w) for m,w in coeff.items() if w]
keys = {j for i,j,w in terms}
sel = {j:[i for i in range(9) if (j >> i)&1] for j in keys}
least = F(1)
for r in range(4096):
    num = den = 0
    for k in range(16):
        q = 16*r+k
        s = [sign(1 << i,q) for i in range(16)]
        z = prod(5+field(x)*s[i] for i,(x,y) in enumerate(C))
        h,g = zip(*(star(x,y,s) for x,y in H))
        W = z*prod(h)
        avg = {j:(W//prod(h[i] for i in v))*prod(g[i] for i in v)
               for j,v in sel.items()}
        den += W
        num += sum(w*sign(i,q)*avg[j] for i,j,w in terms)
    least = min(least,(1+F(num,d*den))/2)
print(least)
assert least > F(50821,100000)
\end{verbatim}
}

\end{document}